\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Low-Energy Asymptotic Completeness at Arbitrary Finite Coupling for the Translation-Invariant Pauli--Fierz Model without Infrared Cutoff},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Mathematical physics},
  allcolors=black,
  pdfborder={0 0 0}
}
\newtheorem*{maintheorem}{Main theorem}
\title{Low-Energy Asymptotic Completeness at Arbitrary Finite Coupling for the Translation-Invariant Pauli--Fierz Model without Infrared Cutoff}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove low-energy asymptotic completeness for one spinless electron in the
three-dimensional translation-invariant Pauli--Fierz model without an infrared
cutoff. The ultraviolet form factor is smooth, radial and compactly supported,
with a nonzero constant value near zero. For every fixed finite real charge,
the incoming and outgoing wave operators exhaust the physical spectral
subspace in an interval of positive width starting at the spectral minimum.
The width may depend on the charge and the form factor. The channel
combines a moving electron with radiation displaced according to its velocity.
At zero momentum, compactness of sequences of unit vectors in shrinking
spectral slices gives a starting gap for the hard fibers. Keeping the full
recoil as the cutoff decreases yields a twice continuously differentiable
dispersion with positive curvature near zero. Local photon estimates then
give a uniform bound strictly below one on the distance of every unit
packet in the interval to a single scattering range.
\end{abstract}

\section{Model and meaning of completeness}
\label{sec:model}

For a moving electron of charge \(e\ne0\), the soft field can have
arbitrarily little energy and still have a displacement of infinite
squared norm. At nonzero group velocity the soft contribution to
that norm contains \(\int_0^\delta du/u\), whereas its energy contains only
\(\int_0^\delta du\). Even close to the spectral minimum one therefore encounters
moving fibers with no ground vector in Fock space. If the radiation is measured
relative to the field of the moving electron, does the resulting channel account
for every state in a whole energy interval?

Jiaxu Wen~\cite[Theorem~1]{Wen} answered this question at weak coupling
\(0<\alpha<\alpha_0\) with a sharp ultraviolet cutoff and prescribed
Chen--Fr\"{o}hlich--Pizzo (CFP) scattering packets. We use a smooth ultraviolet
profile and construct the displaced channel directly. For each fixed charge,
including zero and either sign of nonzero charge, we find a positive energy
window. Section~\ref{sec:context} compares the two channel constructions.

\paragraph{Model.}
The electron moves in \(\mathbb R^3\) without an external potential.
Write \(p=-i\nabla_x\) and \(\mathcal H=L^2(\mathbb R^3_x;\mathcal F)\),
where \(\mathcal F\) is the symmetric Fock space over the transverse
subspace of \(L^2(\mathbb R^3_k;\mathbb C^3)\).
For a unit vector \(n\), let \(\Pi(n)=I-n\otimes n\) be the orthogonal
projection onto the plane perpendicular to \(n\).

Use units with bare mass and light speed one. Take a real radial smooth compactly
supported ultraviolet function equal to a nonzero constant near zero. In the
transverse-vector convention put
\[
  \begin{aligned}
    &G_i(k)=\kappa(|k|)|k|^{-1/2}\Pi(\hat k)e_i, \\
    &A_i(x)=\Phi(e^{-ikx}G_i),\quad \Phi(g)=a^*(g)+a(g).
  \end{aligned}
\]
Here \(kx=k\cdot x\), and the inner product is linear on the right. Absorb Fourier
normalization constants in \(\kappa\). Write
\(H_f=d\Gamma(\omega),\ P_f=d\Gamma(k),\ \omega=|k|\). The Hamiltonian is the form sum
\[
  \begin{aligned}
    &H=\tfrac12(p-eA(x))^2+H_f, \\
    &H(q)=\tfrac12 V(q)^2+H_f,\quad V(q)=q-P_f-eA(0).
  \end{aligned}
\]
The fiber identification in the direction from fibers to physical space is inverse
Fourier transformation followed by multiplication by \(e^{-ixP_f}\). The real number
\(e\) is fixed and finite. All constants and all choices of sufficiently small scales
below can depend on it. Put \(E(q)=\inf\operatorname{spec}H(q),\ E_*=E(0)\).

\paragraph{Scattering channel.}
For \(q\) in a ball \(B\) centered at zero, write \(v(q)=\nabla E(q)\). The channel used
here is
\[
  \mathcal C=L^2(B,dq;\mathcal F),\qquad
  f_q(k)=
  \frac{e\sum_i v_i(q)G_i(k)}{|k|-k\cdot v(q)}.
\]
A smooth compensator \(d_q=\zeta(|k|) f_q\) uses \(\zeta=1\) near zero, supported in a
sufficiently small fixed ball. The choice away from zero is immaterial up to a Fock Weyl
operator. With \(W(g)=\exp(a^*(g)-a(g))\), the channel time and space generators are
\begin{equation}\label{eq:generators}
  (E(q),q)+\lim_{a\downarrow0}W(-1_{\omega>a}d_q)^*
  (H_f,P_f)W(-1_{\omega>a}d_q).
\end{equation}
The limit is meant on the groups. The Weyl relations give strong convergence, locally
uniform in the group parameters, since \((e^{-i(s\omega+b\cdot k)}-1)d_q\) is square
integrable and the sine phase is absolutely integrable. In particular the radiation
energy is nonnegative. The displaced number density is that of \(a-d_q\). A wave map
must realize the corresponding outgoing photon fields on annuli away from zero, and
intertwine \eqref{eq:generators} with energy and total momentum. Completeness requires
its range to contain the \emph{whole} physical spectral subspace below \(E_*+\Delta\)
for some \(\Delta>0\). Time reversal gives the incoming version.

\begin{maintheorem}
For each fixed finite real \(e\) there are a ball \(B\) of positive radius
and a number \(\Delta>0\) such that the spinless model above admits incoming
and outgoing isometries from this channel, with equality of spectral subspaces
as in \eqref{eq:range} for \(H<E_*+\Delta\).
\end{maintheorem}

The charge and the ultraviolet function are fixed before any scale is selected. The
interval is qualitative and can shrink with the charge. It contains moving packets,
since \(E\) is strictly convex near zero and the displaced field can have arbitrarily
small mean energy. To see the latter, compensate \(d_q\) above a small frequency in a
coherent trial vector. The remaining mean radiation energy is
\(\int_{u<a}u |d_q|^2=O(a)\).

\paragraph{Strategy of proof.}
The first difficulty is spectral. A gap for a hard fiber is useful only if it
persists as softer photons are admitted. In Sections~\ref{sec:scales}
and~\ref{sec:hard} we prove compactness for sequences drawn from the entire
low-energy projection at zero momentum. Simplicity of the limiting ground
state then forces that projection to have rank one. With the charge fixed, a
small starting frequency makes the centered recoil error small enough to
propagate the gap for moving hard fibers.

The second difficulty is to control an arbitrary packet without limiting the
number of soft photons far from the electron. We follow the preparation,
comparison and distance argument of Wen~\cite[Supplement, Sections~2--10]{Wen}.
In Sections~\ref{sec:propagation}--\ref{sec:identification} the packet first
evolves for a time of its own, until the incoming tails are small. We then
restart the clock at \(T_j=r_j^{-1-1/100}\). On each interval we count photons
near the electron and use the derivative of the hard ground vector in
\eqref{eq:corrector} to cancel the linear velocity fluctuation. Subtracting
the local displacement leaves the detached radiation outside a moving cone.
The resulting comparisons are contractive and their errors in
\eqref{eq:telescoping} are summable.

The limit must still belong to a single channel. In Section~\ref{sec:limit}
we cancel the singular Weyl factors at a common infrared cutoff.
Part~(i) of \eqref{eq:convergence} recovers a channel datum from any
recursion. Part~(ii) gives the forward map \(W_J=W_+J\) with a momentum cutoff
\(J\). In Section~\ref{sec:range} intertwining for both signs of time makes
the range reducing, so the offset between the two clocks leaves the distance
to it unchanged. A missing spectral component would give a unit vector at
distance one, contrary to \eqref{eq:distance}. Testing the free spectator
modes on annuli then recovers the original transverse field.

\section{Scale convention and elementary bounds}
\label{sec:scales}

Use a smooth real partition of unity in squares on the positive radial axis. Besides the
upper part there are bands \(j=0,1,\ldots\), \(r_j=2^{-j}b\), with functions
\(\theta_j\) supported in \([r_j/2,2r_j]\) and uniformly smooth after dilation. The
upper part is supported in \([b,\infty)\). One construction takes successive differences
of squares of smooth nested cutoffs, using a sine and cosine transition flat at both
ends. Equivalently start with a fixed dyadic partition and group all larger scales into
the upper part. Choose \(b\) dyadic.

The isometry \(h\mapsto(\theta_j h)_j\) adds free spectators. In a band use
\(u=|k|, n=\hat k\) and absorb the Jacobian by multiplying the wave function by \(u\).
Thus \(G_{j,i}(u,n)=\theta_j(u)uG_i(un)\) and
\[
  \|\partial_u^l G_{j,i}\|\le C_l r_j^{1-l}.
\]
For radial Fourier analysis we extend each band by free spectator modes
to the whole line, with dispersion \(|u|\) and momentum \(un\). Before the
separating rotations the state is vacuum outside the positive band supports.
The hard Hamiltonians act on the restricted supports, including the upper
band \([b,\infty)\). Its coupling has compact support and its lower frequency
is fixed. The small-band estimates impose no upper energy bound on a
decoupled photon.

Throughout, regular photon tests have finitely many sectors and smooth
transverse wave functions compactly supported in the interiors of finitely
many positive bands, including the upper band when present. Take Schwartz
electron data. This class is dense by truncation and smoothing. Zero extension
in every radial variable is smooth, which matters for rapid Fourier decay.
Even a constant on a bounded interval has a boundary term of order \(1/y\)
after zero extension. We remove the test restriction on annuli in
Section~\ref{sec:range}.

Let \(H_j(q)\) contain the upper part and bands with indices \(<j\), and \(E_j\) its
spectral bottom. A subscript \(s\) denotes remaining soft bands, or the next band in a
single step. If \(r=r_j\), then
\begin{equation}\label{eq:soft-bound}
  \|A_s\xi\|\le C(\sqrt r\|H_s^{1/2}\xi\|+r\|\xi\|),\qquad |P_s|\le H_s.
\end{equation}
These follow from the annihilation bound with weight \(\omega\) and the CCR. They hold
with \(G\) replaced by \(k f_q\) for bounded subluminal velocities. Domains of the forms
are the free form domains by the two triangle inequalities and \eqref{eq:soft-bound}
applied also to the entire field. Finite smooth photon vectors form a form core by
truncation and smoothing. The pull-through computations below can be made in weak form
on annuli, where \(a(k)\) is square integrable on the form domain. To justify products
of annihilators one may first use bounded photon-sector truncations. More detail on
higher powers is given below.

\subsection{Positivity and a lower bound on the dispersion}

For the spinless fiber, Hiroshima~\cite[Theorem~3.5 and
Corollaries~3.6--3.8]{Hir} proved positivity improvement after rotation,
uniqueness at zero momentum when a ground state exists, and the minimum
at zero. We also need a quantitative lower bound away from the minimum.
The same phase decomposition gives an integer scaling inequality.
For every hard cutoff and also for the limiting Hamiltonian,
\begin{equation}\label{eq:phase-scaling}
  E(q)\ge E(0),\qquad E(mq)-E(0)\le m^2(E(q)-E(0))\quad(m=1,2,\ldots).
\end{equation}
Here and below the same notation in a general estimate can denote the hard version. To
see this, use the real Gaussian realization of Fock space for the conjugation
\(h(k)\mapsto\overline{h(-k)}\), after a constant quarter-turn of the creation
operators. The real field coordinates are the Segal fields for the real subspace. The
free field form is the squared norm of the Gaussian gradient weighted by \(\sqrt\omega\)
(with the Gaussian normalization fixed by the one-particle isometry). The operators
\(-i(P_{f,i}+eA_i)\) in the rotated representation are real first-order derivations plus
real multiplication. Indeed the translations are second quantizations of orthogonal maps
of the real space, and the rotated field is a real multiple of creation minus
annihilation, a derivative plus multiplication. These facts follow on cylinder
polynomials from the Hermite recurrence.

For a function \(R e^{i\alpha}\), the kinetic squares split into the squares on \(R\)
and the squared phase derivatives with momentum \(q\), weighted by \(R^2\). The free
form splits in the same way without momentum.

Taking the modulus proves the first assertion. Replacing the phase by \(m\alpha\)
multiplies the phase part by \(m^2\) at momentum \(mq\). The maps \(z\mapsto |z|\) and
\(z\mapsto |z|(z/|z|)^m\), set to zero at zero, are Lipschitz. The calculation on smooth
cylinders extends by Sobolev chain rule and form lower semicontinuity, or by smoothing
these maps at zero before taking the form infimum.

Simplicity at zero follows from irreducibility. The modulus inequality
implies positivity preservation by the semigroup, as one sees by minimizing
the resolvent quadratic functional against nonnegative data. If there is a
nonnegative ground vector, the ideal
supported on its positivity set is invariant by domination, initially for functions
bounded by multiples of the vector. Any invariant measurable ideal reduces the
self-adjoint semigroup. The projection of the constant one onto it is then an indicator
of finite free field form. Such an indicator has zero gradient by the chain rule, hence
is constant since \(\ker H_f=\mathbb C\Omega\). Thus every nonzero nonnegative ground
vector is strictly positive.

The positive and negative parts of any real ground vector are ground vectors when
nonzero, by the modulus inequality and the variational principle. This proves
simplicity.

The vacuum bound on \(E(0)\) is uniform in the cutoffs. In a normalized vector of energy
expectation \(L\), the triangle inequality for means gives
\[
  |q|\le \sqrt{2L}+L+C_e\sqrt L.
\]
Choose \(R\) so large that \(E(q)\ge E(0)+1\) for \(|q|\ge R\) uniformly. Taking
\(m=\lceil R/|q|\rceil\) in \eqref{eq:phase-scaling}, and using the trial momentum shift
at zero for the upper bound, gives
\begin{equation}\label{eq:dispersion}
  \frac{|q|^2}{(R+|q|)^2}\le E(q)-E(0)\le \tfrac12|q|^2 .
\end{equation}
For the upper bound one can use real almost minimizers at zero, for which the velocity
mean vanishes. A second useful consequence of positivity, by optimizing the momentum
shift in a normalized vector, is
\begin{equation}\label{eq:velocity}
  |\langle V(q)\rangle|^2\le 2\langle H(q)-E(0)\rangle.
\end{equation}
In particular all these statements are uniform in the scale. No group velocity has been
identified with the norm of the microscopic velocity.

\subsection{Starting gap at zero momentum}

Hasler and Siebert~\cite[Theorem~2 under Hypothesis~A]{HSzero} proved
existence of a spinless ground state at zero momentum for arbitrary coupling
with a sharp ultraviolet cutoff. For the induction we need to exclude a
second state even in a shrinking energy interval. We show that for every
sufficiently small hard scale \(r\) the projection of \(H_j(0)\) onto energies
up to \(E_j(0)+r/8\) has rank one. We work in a common physical Fock space
for the coupled part. At each radius rotate the hard copies to the direction of their
coupling, whose scalar multiplier is
\((\sum_{i<j}\theta_i^2+\theta_{\mathrm{upper}}^2)^{1/2}\). The orthogonal spectators
cost at least \(r\) by \eqref{eq:phase-scaling} and the fiber decomposition, so are
absent. Extend missing modes by vacuum.

The hard bottoms converge to the full bottom at zero. The upper limit follows from trial
vectors supported off zero, the lower from adding back the missing coupling in vacuum,
at cost \(O(r^2)\) in the original split representation. Equivalently in the single-copy
picture the coupling difference is supported below \(2r\) and has vanishing relative
form bound by \eqref{eq:soft-bound}.

Write \(D=H_j(0)-E_j(0)\), \(L_k=H_j(-k)-E_j(0)+|k|\). For unit vectors \(\xi\) in the
specified projection, the weak pull-through formula iterated on the band is
\begin{equation}\label{eq:pull-through}
  a(k)\xi=e\sum_{m\ge0} L_k^{-m-1}G_j^{\mathrm{hard}}(k)\cdot V(0) D^m\xi.
\end{equation}
Here the combined form factor is in three-dimensional measure. The dot uses
transversality. Indeed \(L_k a(k)\xi=a(k)D\xi+eG_j^{\mathrm{hard}}(k)\cdot V(0)\xi\).
The remainder tends to zero in annular \(L^2\) since \(L_k\ge |k|\ge r\) on the hard
support and \(\|D^m\xi\|\le(r/8)^m\), with the same bound up to a constant in form norm.

By \eqref{eq:velocity} and the momentum shift, \(D+|k|\le C L_k\) for bounded \(|k|\).
Polarizing \eqref{eq:velocity} gives
\[
  \|(D+s)^{-1/2} V_i(0)(D+s)^{-1/2}\|\le C/\sqrt{s}.
\]
Consequently \(\|L_k^{-1}V_i(0)D^m\xi\|\le C|k|^{-1/2}(r/8)^m\). In particular
\(\|a(k)\xi\|\le C|k|^{-1}\) and it vanishes beyond the ultraviolet support.

On any fixed closed annulus away from zero the first momentum derivatives are uniformly
bounded for small enough \(r\), by differentiating \eqref{eq:pull-through}, using the
velocity form bound between resolvents. The transverse-vector description avoids
singular polarization frames.

The norm of the part with a photon below \(a\) is thus \(O(\sqrt a)\), and the mean
photon number is bounded. On finitely many sectors away from zero the derivative bounds
in each variable give compactness by Rellich. Any sequence of such vectors has a
strongly convergent subsequence. Its limit is a ground vector at zero by the form
convergence on low-energy vectors just described. Two orthogonal vectors along a
sequence would contradict simplicity. This proves the starting gap and also existence at
zero.

\section{Moving hard ground states}
\label{sec:hard}

A photon at the hard threshold costs energy of order \(r\). This sets the scale on which
the moving ground state can remain isolated as the cutoff falls. At small
coupling, CFP~\cite[Theorem~III.1 and Section~IV]{CFP2} obtain a hard gap
and a shell induction, and Fr\"{o}hlich and Pizzo~\cite[Theorem~III.3 and
Corollary~III.4]{FP} control second derivatives and the effective mass.
At arbitrary charge Hasler and Siebert~\cite[Theorems~3.1, 3.4 and~3.5]{HSir}
obtain dressed ground states in the spinless case for almost every
momentum \(q\) with \(|q|<1\), with convergence along suitable photon-mass subsequences.
Here we need uniform control at every momentum in a neighborhood of zero.
The gap will concern only the hard fibers. The dispersion will converge
on that neighborhood in \(C^2\).

For sufficiently small initial \(b\), on a ball of radius \(c\sqrt b\), with a smaller
concentric ball understood in derivative estimates, the following bounds hold. Write
\(r=r_j\), \(v_j=\nabla E_j\), and \(\phi_j\) for normalized ground vectors.
\begin{equation}\label{eq:induction}
  \begin{aligned}
    &\operatorname{gap}_j\ge g r,\qquad \|E_j''\|\le C,\qquad E_j\longrightarrow E\quad\text{in }C^2, \\
    &E_{j+1}(q)=E_j(q)-d_j(v_j(q))+O(r^{1+1/8}),\qquad |v_{j+1}-v_j|\le C r^{1/2+1/16}, \\
    &\|\phi_{j+1}(q)-\phi_j(q)\otimes W(f_{j,v_j(q)})\Omega\| \le C r^{1/8},\qquad \|\nabla\phi_j(q)\|\le C r^{-1/2}.
  \end{aligned}
\end{equation}
Here \(g>0\) is fixed, \(f_{j,w}= e w\cdot G_j/(u-k\cdot w)\), and
\(d_j(w)=\int (u-k\cdot w)|f_{j,w}|^2\). The norm of \(f_{j,w}\) on a single band is
uniformly bounded for \(|w|\le1/4\).

\paragraph{Initial analytic neighborhood.}
At scale \(b\), \eqref{eq:velocity} bounds a complex momentum perturbation
\(z\cdot V+z^2/2\) between two factors \((D+b)^{-1/2}\) by \(C(|z|/\sqrt b+|z|^2/b)\).
Resolvent expansion on a circle of radius \(b/32\) therefore gives a simple analytic
eigenvalue for \(|z|<c_0\sqrt b\), with a real gap at least \(b/32\) after reducing
\(c_0\). The eigenvalue varies by \(O(b)\), so Cauchy's estimate bounds its Hessian on a
smaller ball by an absolute constant \(M_0\).

In this argument and below, the resolvent expansion follows by factoring the form
through the positive reference square root. If the perturbation between inverse square
roots has norm \(a\), resolvents on a contour a fixed fraction of the gap away from the
reference spectrum differ by \(O(a/r)\), and the contour projections differ by \(O(a)\).

\paragraph{Induction step.}
Reserve nested balls, starting within this smaller ball, losing distances
\(h_j=c_1\sqrt b/(j+1)^2\) with sum at most half the initial radius. Assume a Hessian
bound \(M_0+1\) on the current ball and gap \(g r\), say \(g=1/128\).

At a point \(q\) of the next ball put \(D=H_j(q)-E_j(q),\ U=V_j(q)-v_j(q)\). The ground
expectation of \(U\) vanishes. Testing the variational principle at shifts of length at
most \(h_j\) and optimizing gives
\begin{equation}\label{eq:centered-velocity}
  |\langle U\rangle|\le C(\sqrt{\langle D\rangle}+\langle D\rangle/h_j).
\end{equation}
Fix \(w=v_j(q)\) throughout the complex momentum variation and put
\(f=f_{j,w}\). On finite smooth vectors we first expand the form of
\(W(f)^*H_{j+1}(q+z)W(f)\). Writing \(Y=W(f)^*(P_s+e A_s)W(f)\), we obtain
\begin{equation}\label{eq:weyl-shift}
  H_j(q+z)+H_s-w\cdot P_s-d_j(w) -(U+z)\cdot Y+Y^2/2.
\end{equation}
Here \(Y=P_s+\Phi(k f_{j,w}+eG_j)+c_s\) with \(|c_s|\le Cr\).
The old and new momenta can be large and nearly opposite. Thus
\eqref{eq:weyl-shift} is a core expansion. Its separate kinetic squares
need not be finite on the form domain. Write \(P_h,H_{f,h}\) for the old
field momentum and energy, including the upper band. The two triangle
inequalities following \eqref{eq:soft-bound} give the common form domain
\[
  \mathcal Q=D(P_h+P_s)\cap D((H_{f,h}+H_s)^{1/2}).
\]
The sum \(P_h+P_s\) means multiplication by the total momentum on its
maximal domain. For instance, choose \(k_s\) inside the new band and an
integer \(L\) with \(-Lk_s\) inside the upper band. In a normalized sector
packet with \(n\) upper photons near \(-Lk_s\) and \(Ln\) new ones near
\(k_s\), take all widths \(O(n^{-2})\). The total momentum is \(O(1/n)\)
while the energy and each separate momentum magnitude grow linearly in
\(n\). Summing these orthogonal packets with amplitudes \(n^{-3/2}\)
gives a vector in \(\mathcal Q\) with infinite soft momentum square.

At this fixed scale \(f,\sqrt u f,kf,kf/\sqrt u\) are square integrable.
By the translated annihilation formula the free energy square-root norm
of \(W(\pm f)\psi\) is at most that of \(\psi\) plus
\(\|\sqrt u f\|\|\psi\|\). Moreover
\[
  W(\pm f)^*(P_h+P_s)W(\pm f)
   =P_h+P_s\pm\Phi(kf)+\int k|f|^2 .
\]
The coherent series gives these formulas on the core, even though the
shifted vectors can have infinitely many sectors. The field bound
\eqref{eq:soft-bound} and density extend both shifts to bounded maps in
the form norm. They are inverses, so each maps \(\mathcal Q\) onto itself.

Before taking the closure, collect \(P_s^2/2\) and the mixed recoil term
with the old kinetic energy. The resulting reference form on \(\mathcal Q\)
has the bounds
\begin{equation}\label{eq:recoil}
  \begin{aligned}
    &K=H_j(q-P_s)+H_s-E_j(q), \\
    &K\ge c H_s,\quad K\ge c(D+H_s)\ \text{on }H_s\le1.
  \end{aligned}
\end{equation}
For the first inequality, the square root of \(2(E_j-E_j(0))\) is 1-Lipschitz by
\eqref{eq:velocity} and momentum translation of minimizing sequences. Thus the drop in
\(E_j\) is at most \(|q||P_s|\) (integrate the lower Lipschitz cone, using
\eqref{eq:dispersion}).

For the second inequality, condition on the soft momenta. In the identity for \(D\) in
terms of \(K\), the cross term \(P_s\cdot V_j(q-P_s)\) in absolute form mean is bounded
by \(H_s\sqrt{2(E_j(q)+\langle K\rangle)}\le C(H_s+\langle K\rangle)\) when \(H_s\le1\),
and \(P_s^2\le H_s\) there.

The comparison operator for the contour is \(K-d_j(w)\) plus the momentum perturbation
\(z\cdot(V_j(q)-P_s)+z^2/2\), with energy origin adjusted by \(E_j(q)\). On the new
vacuum it is exactly \(H_j(q+z)-d_j(w)\) in the original energy convention. On its
complement the gap at real \(z=0\) is at least \((1-|q|)r/2\).

In particular \(V_j(q)-P_s\) acts as one kinetic expression on
\(\mathcal Q\). Put \(C_s(z)=V_j(q)-P_s-w+z\) and
\(B_s=Y-P_s\). Suppressing \(z\), the remainder in \eqref{eq:weyl-shift} is
\[
  -\tfrac12(C_s\cdot B_s+B_s\cdot C_s)+B_s^2/2 .
\]
More precisely, for \(\varphi,\psi\in\mathcal Q\) its form is
\[
  -\tfrac12\langle C_s(\bar z)\varphi,B_s\psi\rangle
  -\tfrac12\langle B_s\varphi,C_s(z)\psi\rangle
  +\tfrac12\langle B_s\varphi,B_s\psi\rangle ,
\]
with components summed. Each operator acts only once on a form vector.
The kinetic square and \eqref{eq:soft-bound} give continuity in the form
norm, using \(H_s\le C K\) from \eqref{eq:recoil}. Thus the regrouped
expression agrees by density with the closed Weyl transform on \(\mathcal Q\).

For estimates we can move the velocity to either side at a controlled cost.
Transversality removes the commutator with the \(eG_j\) part,
while \(\sum_i[P_{s,i},B_{s,i}]=a^*(u^2 f_{j,w})-a(u^2 f_{j,w})\). The coefficient has
norm \(O(r^2)\) and weighted norm \(O(r^{3/2})\) after division by \(\sqrt u\). By
\eqref{eq:recoil} and the field bound the commutator costs \(O(r)\) between two
\((K+r)^{-1/2}\).

The entire perturbation between two \((K+r)^{-1/2}\) is \(O(r^{1/8})\) uniformly for
\(|z|\le c_2\sqrt r/(j+1)^2\). Indeed \(\|B_s(K+r)^{-1/2}\|\le C\sqrt r\).

Split at \(K=\delta=r^{3/4}\). If one side is high, put the velocity on that side,
costing \(C/\sqrt\delta\). If both sides are low, one must also bound the part of
\(B_s\) leaving the low space. The following argument gives this bound without assuming
that the spectral projection commutes with the field.

On \(K\le\delta\) we have \(H_s\le C\delta\) and
\(\|D^{1/2}\xi\|\le C\sqrt\delta\|\xi\|\). More precisely
\(\|D^{1/2}\xi\|\le C\|(K+r)^{1/2}\xi\|\). Since \(D\) acts only on the old modes,
\eqref{eq:soft-bound} gives
\[
  \begin{aligned}
    \|B_s\xi\|&\le C\sqrt r\|(K+r)^{1/2}\xi\|, \\
    \|D^{1/2}B_s\xi\|&\le C\sqrt{r\delta}\|(K+r)^{1/2}\xi\|.
  \end{aligned}
\]
Polarization of \eqref{eq:centered-velocity} bounds the norm of
\((D+\delta)^{-1/2} U_i (D+\delta)^{-1/2}\) by \(C(\delta^{-1/2}+h_j^{-1})\). Inserting
the two square roots gives the required estimate, since the first vector costs
\(C\sqrt{\delta/r}\) and the second \(C\sqrt{r\delta}\). The \(P_s\) and \(z\) terms are
smaller. In particular \(\delta/h_j\le C r^{1/8}\) for the dyadic sequence.

The relative bound just proved makes the remainder a small form perturbation
on \(\mathcal Q\). We use this same closed form for the complex contour and
for the real min--max argument. For the contour subtract \(z\cdot w\) as
well. On \(H_s\le1\),
\eqref{eq:centered-velocity} and \eqref{eq:recoil} bound the sandwiched centered
velocity by \(C(r^{-1/2}+h_j^{-1}+1)\). On \(H_s>1\) the kinetic square suffices. Thus
\(c_2\) can be fixed so small that the comparison resolvent has uniform bounds on a
circle of radius \(g r/4\) about the shifted reference bottom. The sole enclosed
eigenvalue belongs to the new vacuum sector.

For real momentum at the center, the min--max principle and the relative perturbation
bound retain a gap at least \(g r/2\) if \(b\) is small. Integrating the resolvent
difference, also with the spectral parameter minus the center as weight, gives a
difference of projections \(O(r^{1/8})\) and of eigenvalues \(O(r^{1+1/8})\) throughout
the complex ball. For the latter conclusion one can evaluate the two rank-one contour
integrals between the same reference ground vectors and divide by their nonvanishing
projected overlaps.

Cauchy's estimate for the difference \(E_{j+1}(q+z)-E_j(q+z)+d_j(w)\), where \(w\) is
\emph{fixed}, costs \(C(j+1)^2/\sqrt r\) per derivative. The Hessian increments sum to
at most \(C\sum_j(j+1)^4 r_j^{1/8}<1\) for small \(b\). This closes the bootstrap.

Choose real eigenvectors in the original momentum representation, where the form factors
are real, with positive overlap after the real Weyl shift in \eqref{eq:weyl-shift}.
Differentiation gives
\begin{equation}\label{eq:derivatives}
  \begin{aligned}
    &R_j=(H_j-E_j)^{-1}_{\phi_j^\perp}, \\
    &\partial_i\phi_j=-R_j U_i\phi_j,\qquad E_{j,ii}''=1-2\|R_j^{1/2} U_i\phi_j\|^2.
  \end{aligned}
\end{equation}
Together with the gap this proves the last estimate of \eqref{eq:induction}. The full
bottom is the limit by \eqref{eq:soft-bound}, \eqref{eq:recoil}, embedding the hard
trial vectors with soft vacuum, and form comparison with the decoupled soft Hamiltonian.
The added spectators have no effect on the bottom at these momenta. In fact the physical
dispersion itself satisfies the Lipschitz argument of \eqref{eq:recoil}, so minimizing
over an extra momentum of energy at least its magnitude cannot lower the bottom when
\(|q|<1\).

In detail the unshifted comparison has kinetic velocity \(V_j(q)-P_s\), so the
perturbation has relative bound \(O(\sqrt r)\) against the unshifted energy plus one.
This is sufficient for identification of the limit.

By \eqref{eq:dispersion}, \(E''(0)\ge 2R^{-2} I\). Continuity gives positive curvature
on a possibly smaller ball. For the scattering estimates only \eqref{eq:induction}, a
bounded Hessian and a small velocity are needed. With
\[
  D_s(w)=\sum_{i\ge j}d_i(w),\qquad r=r_j,
\]
summing \eqref{eq:induction} yields
\begin{equation}\label{eq:energy-tail}
  E_j(q)-D_s(v_j(q))=E(q)+O(r^{1+1/8}),\qquad
  |v_j(q)-v(q)|\le C r^{1/2+1/16}.
\end{equation}
The summation uses \(\|d_i'\|\le C r_i\).

\subsection{The obstruction to a Fock mass shell}

The obstruction explains the displacement in \eqref{eq:generators}.
We give the weak resolvent argument of Hasler and
Herbst~\cite[Theorem~3 and Lemmas~7--9]{HHabsence} in our spinless setting.
The spin terms drop out and the smooth ultraviolet profile enters the
leading infrared coefficient only through \(\kappa(0)\). This argument is
independent of the range proof. Assume \(e\ne0\) and \(0<|v|<1\) at a
differentiability point of \(E\). Suppose there were a
normalized Fock ground vector \(\psi\). With \(L=H(q-un)+u-E(q)\), \(L\ge c u\) for
small \(u\) uniformly in \(n\). The bounded family \(u L^{-1}\) has weak limits
supported on the ground projection \(P\), by testing against \((H(q)-E(q))\eta\) on a
core. Testing against ground vectors and using \(PV_iP=v_iP\) from the two one-sided
variations gives the unique limit \((1-n\cdot v)^{-1}P\).

Pull-through consequently gives the weak leading term
\[
  u^{3/2}a(un)\psi\ \rightharpoonup\ e\kappa(0)\frac{\Pi(n)v}{1-n\cdot v}\psi .
\]
Pair with a finite-sector vector having nonzero overlap with \(\psi\). This scalar
annihilation amplitude must be in \(L^2(d^3k)\) by the sector formula, which contradicts
the logarithmic integral by Fatou for \(e\ne0\). Infinite mean photon number alone would
not give this contradiction. For zero charge or zero velocity the leading
coefficient vanishes and the argument gives no exclusion. Distinct velocities
give different angular functions, as seen by taking a direction perpendicular
to both and using continuity. In the collinear case they need not be linearly
independent at a fixed direction.

\section{Estimates for identifying outgoing modes}
\label{sec:propagation}

For a band of size \(s\) write \(a_s\xi\) for the one-photon removal map, with its
radial variable and angle retained. Its squared norm is the band number expectation. Use
\[
  y=i\partial_u,\qquad B_n=y-n\cdot x .
\]
The index \(n\) here is a direction. Radial Fourier transformation turns
\(B_n\) into multiplication by the photon position relative to the electron.
For the free evolution on the extended line,
\(e^{it|u|}y e^{-it|u|}=y+t\,\mathrm{sgn}(u)\).
We use the drift \(+t\) on positive-frequency input. It also holds on the
whole line for the linear generator \(u\). The actual energy is \(|u|\),
and Section~\ref{sec:identification} estimates leakage across zero.

Write \(A_s^{[m]}\) for simultaneous removal of \(m\) photons of this band,
with all labels retained. Set \(\epsilon=1/100\), \(L_s=s^{-1-\epsilon}\).
A bound is \emph{rapid} at size \(s\) if it is \(C_Ns^N\) for each prescribed
power \(N\). In the inverse argument we fix a finite set of such powers
before choosing the packet. Only the time needed to attain the bounds
may depend on that packet.

\subsection{Domain and propagation facts}

\begin{enumerate}
\item\label{fact:domains}
For spectrally bounded vectors, \(\|(1+H_f)^a\xi\|+\|V(1+H_f)^a\xi\|\le C_a\|\xi\|\) for
each fixed nonnegative half integer \(a\). This also holds for hard ground vectors,
uniformly in the scale and bounded momenta.

For the equality of free and interacting operator domains and the core
property under field regularity assumptions, see Hasler and
Herbst~\cite[Theorems~6--7]{HHdomain}. We give the argument with weights,
since the removal formulas also require higher moments on resolvent vectors.
Put \(L_M=(1+H_f)/(1+H_f/M)\), \(M\ge1\). Commuting a power through a
creation or annihilation operator by shifting its energy argument gives
\(\|[V,L_M^a]\eta\|\le C_a\|L_M^a\eta\|\). Indeed the relative finite difference of the
scalar multiplier for an energy increment \(u\) in the ultraviolet support is bounded by
\(C_a u/(1+H_f)\), with the lower energy as argument. Apply the weighted annihilation
and creation bounds. The same calculation gives
\(\|L_M^{-a}[V,L_M^a] L_M^a\eta\|\le C_a\|L_M^a\eta\|\).

Test the form against \(L_M^{2a}\xi\), commuting one power to each side in the velocity
term. The commutator terms are bounded by
\(C_a\|L_M^a\xi\|(\|V L_M^a\xi\|+\|L_M^a\xi\|)\). The right hand side is bounded by
\(\|L_M^a H\xi\|\|L_M^a\xi\|\). Taking the supremum on the spectral space and then
\(M\to\infty\) advances the estimate by one half power.

The same induction works for \(\partial_i\phi_j\) with loss \(O(r_j^{-1/2})\) by its
inhomogeneous eigenvalue equation \eqref{eq:derivatives}. In particular all fixed
moments of the number in bands above \(r/2\) cost at most fixed powers of \(r^{-1}\).
Only the energy moments have a uniform bound as \(r\to0\).

Here and in the pull-through formulas one may work with an operator core as follows.
Write \(L=H_f+1\), \(D=p-eA\) in the laboratory representation and use the corresponding
shifted velocity in a fiber. If \(\psi\in D(H)\), test against \(L_M\psi\) in the
preceding estimate at \(a=1/2\). On the right use \(\|H\psi\|\|L_M\psi\|\), absorbing by
\(L_M^2\le L L_M\). The lower-order commutators are absorbed by the velocity square plus
\(C\langle L\rangle\). This gives \(L\psi,L^{1/2}D\psi\in\mathcal H\).

Since \(L^{1/2}A L^{-1}\) is bounded by the same creation and annihilation bounds with
shifted weights, the free momentum times \(L^{1/2}\) also acts on \(\psi\). Expanding
the kinetic square distributionally, with the divergence of the field zero, now gives
the free momentum square in norm.

Conversely the free operator domain gives all these terms by \(2|p|L^{1/2}\le p^2+L\) on
the commuting free variables, with the same argument for fiber momentum. Hence the free
and interacting operator domains agree with equivalent graph norms, and finite smooth
vectors form an operator core. These arguments also work with the auxiliary energy
included in \(L\).

For use in the smooth functional calculus, a nonreal resolvent applied to finite smooth
vectors has all field-energy moments. Repeat the power estimate with
\(H\psi=z\psi+\eta\), starting from \(\|\psi\|\le |\operatorname{Im}z|^{-1}\|\eta\|\).
Each step costs at most polynomial powers of the spectral parameter and inverse
imaginary part and finitely many moments of \(\eta\). The same proof works with a
bounded real momentum shift.

Thus on annuli one can commute removals through the resolvent by testing the resolvent
equation against finite smooth vectors with extra creations, using the core and the
field moments to identify the weak solution. At each stage the uncontracted resolvent is
the shifted one, and the contracted terms have a resolvent on either side of a velocity,
or just a bounded scalar kernel. This gives identities of vectors in the
retained-variable spaces. They extend to inputs with all field moments by approximation
in the finitely many weighted norms involved. The same reasoning justifies testing the
eigenvalue equation and iterating the band identity in \eqref{eq:pull-through}.

\item\label{fact:speed}
There is a smooth bounded real function \(K\) equal to the identity on a fixed interval
about \(E_*\) such that
\[
  \sup_n\|[n\cdot x,K(H)]\|<1/20 .
\]
For this take \(K(E_*+z)=E_*+a F(z/a)\) with \(F\) smooth compactly supported and equal
to the identity near zero. The compressed physical velocity on \(H-E_*\le\delta\) has
norm at most \(\sqrt{2\delta}\) in every direction, by testing momentum translates as in
\eqref{eq:velocity}. In the low-low block the Fourier formula for the commutator costs
\(\int |t\widehat F(t)|dt\) times this bound, up to the Fourier convention. The
high-high block vanishes for small \(a\). Between the support of \(F\) and energies
above \(\delta\) the bound is \(C a/\delta\), by the separated-spectra commutator
equation (integrate the product of the two opposite heat semigroups across the gap). The
velocity applied to the low spectral space is bounded by the kinetic square.

Take \(\delta\) small and then \(a\) small.

All iterated commutators of \(K(H)\) with \(x\) are bounded. To see this, differentiate
the smooth functional calculus of \(H(p+z)\), using \(\|V(H+1)^{-1/2}\|\le C\). For
example extend the scalar function by a Taylor polynomial in the imaginary direction
times a cutoff. Green's formula expresses it as an integral of resolvents with weight
vanishing to arbitrarily high specified order at the real axis. Every fixed number of
derivatives is then integrable. This argument also applies with bounded real momentum
and energy shifts.

The corresponding evolution between half spaces of \(X=n\cdot x\) separated by
\(d\ge |t|/10+D\), \(D\ge1\), has norm \(O_N((1+|t|+D)^{-N})\) in the forbidden
direction, uniformly in \(n\). One proof truncates the generator in the difference of
the two \(X\) coordinates at \(l=(D+|t|)^{1/2}\). Precisely, multiply its operator
kernel by a smooth compactly supported function of \((X-X')/l\), equal to one near zero.
This is Fourier averaging of conjugations by \(e^{i\tau X/l}\). Taylor expansion and the
vanishing higher moments bound the discarded operator by \(O_M(l^{-M})\).

Conjugating the retained generator by \(e^{X/l}\) changes its imaginary part in norm by
at most \(\|[X,K(H)]\|/l+C/l^2\), by the same Fourier argument with the cutoff
multiplied by the exponential. The weighted evolution bound gives exponential decay in
\((D+|t|)^{1/2}\), and the truncation error is at most \(C_M |t|l^{-M}\). Exponential
conjugation here can first be applied on bounded spectral intervals of \(X\), or
justified by the convergent series for the truncated bounded generator acting on
exponentially weighted spaces.

\item\label{fact:tails}
There is a useful variant for contractions between spaces carrying a position variable.
If the first \(M\) iterated commutators (differences of output and input positions) cost
at most \(C_m d_0^m\), cutting their kernels at displacement \(D\) costs
\(C_M(d_0/D)^M\). This follows from the same Fourier averaging. It applies to momentum
multipliers from a Hilbert space into another one, by differentiating their symbols. It
applies also to a retained photon coordinate with position \(y-n\cdot x\) if the symbol
depends smoothly on its radial variable. A photon inserted by \(e^{-ikx}g(k)\) has
displacement from zero in that coordinate controlled solely by radial derivatives of
\(g\). To apply these estimates to products, retain terms whose displacements sum to
less than the available margin and bound the other terms by their operator norms. In a
dyadic sequence with smoothing lengths \(d_i\) increasing geometrically up to \(d\),
allocating margins proportional to \(d_i^{1/2}\) gives a total error \(C_M(d/D)^M\) when
\(D\gg d\).
\end{enumerate}

\subsection{Initial localization at a late time}

Fix the identity region of \(K\) and a smooth cutoff \(\chi\) supported
strictly inside it, equal to one on a fixed neighborhood of \(E_*\).
Eventually \([E_*,E_*+2\Delta]\) will lie in that neighborhood. For the
dense approximation apply a separate smooth energy filter, equal to one
up to \(E_*+\Delta\) on the spectrum and supported below \(E_*+2\Delta\),
to the regular packets of Section~\ref{sec:scales}. The spectral theorem
gives norm approximation throughout the smaller window. Normalize the
resulting packets and write \(\xi(t)=e^{-itH}\xi\).

For any prescribed finite list of orders and margins we can take \(t_0\)
arbitrarily late so that the following estimates hold simultaneously in
all sufficiently small bands.
\begin{equation}\label{eq:localization}
  \begin{aligned}
    \|1_{B_n<-cL_s}a_s\xi(t_0)\|&\le C_N s^N, \\
    \|\prod_{i=1}^m1_{|B_{n_i}|\le C L_s} A_s^{[m]}\xi(t_0)\| &\le C_m s^{-m\epsilon}.
  \end{aligned}
\end{equation}
Here \(c>0\) and \(C>0\) are fixed margins. The constants are uniform
over the unit packets, while \(t_0\) may depend on \(\xi\).
The first inequality bounds the incoming tail far behind the electron.
The second counts photons only in a strip, leaving those far ahead
unrestricted.

The orders can be selected backwards from
\eqref{eq:residual}--\eqref{eq:telescoping}. We need products of degree
at most three, the order-twelve Taylor remainder for
\eqref{eq:reconstruction}, and the fourth power of the old photon number
in the rotation estimate. Take higher moments for the finitely many
H\"{o}lder and Cauchy--Schwarz bounds on these products. Fix their
polynomial losses and the interval length before selecting the powers
of Fourier decay. The estimates below show how to choose those powers,
and then a single preparation time.

The equation for the retained \(m\) variables is
\begin{equation}\label{eq:retained}
  \begin{aligned}
    &(i\partial_t-K(H)-\textstyle\sum u_i)A_s^{[m]}\xi(t) \\
    &\qquad =\sum_{\emptyset\ne I\subset[ m ]} e^{-i\sum_{i\in I} k_i x} C_I(\boldsymbol k) A_s^{[m-|I|]}\xi(t).
  \end{aligned}
\end{equation}
The coefficients, on the support of the retained variables, have bounded operator norms
after factoring out one band form factor per inserted variable, with smooth bounded
energy and momentum dependence. More explicitly, in operator norm their radial
derivatives of total order \(l\), also after any fixed number of position commutators,
are bounded by \(C_{l,m}s^{|I|/2-l}\) pointwise in radial measure. The norm as a map
inserting the variables costs \(C_m s^{|I|}\). A smooth enlarged band cutoff can be used
on noninserted variables.

To see \eqref{eq:retained}, commute the removals through \(K(H)\). Through a resolvent
the uncontracted term shifts its energy argument by the removed energy. The other terms
insert \(e^{-ikx}G_i\) times velocity between two resolvents, or two factors from the
kinetic square when the next removal hits velocity. Moving all plane waves to the left
merely shifts momenta in the intervening resolvents. Integrating the smooth calculus
from item~\ref{fact:speed} proves the bounds, with all shifts bounded.

The uncontracted term is \(K(H+\sum u_i)A_s^{[m]}\xi\). A removal can change
the spectral support. To compare with the generator in \eqref{eq:retained},
insert \(\xi=\chi(H)\xi\) and commute the removals through the fixed
cutoff \(\chi\). On the factor \(\chi(H+\sum u_i)\) the difference of the
two generators vanishes, since \(2ms\) is smaller than the margin to the
edge of the identity region. The contracted terms obey the bounds above.

Testing on the core is justified by the norms in item~\ref{fact:domains}.
For the removal map \(\mathcal A_m\), denote the contracted terms in
\(\mathcal A_m f(H)-f(H+\sum u_i)\mathcal A_m\) by \(R_f\).
The right side of \eqref{eq:retained} is exactly
\[
  R_K\xi(t)+\big(K(H+\textstyle\sum u_i)-K(H)-\textstyle\sum u_i\big) R_\chi \xi(t).
\]
The coefficients, including those of the \(R_\chi\) term, depend only
on the fixed \(K,\chi\), independently of the packet and the final width.

The same calculus at time zero shows that the retained amplitudes of the dense initial
packets have rapidly decreasing tails for \(|B_{n_i}|>D\) when \(sD\gg1\), bounded by
\(C_{M,\xi}s^{-C_m}(sD)^{-M}\). In the term with original photons this follows by
smoothness after zero extension and the lower bound on the original radii.
In the inserted terms the plane waves cancel the position part of \(B_{n_i}\).

Iterate Duhamel in \eqref{eq:retained} until no further source is used or no variables
remain. There are at most \(m\) insertions. A variable inserted \(\tau\) units before
observation has advanced by \(\tau\) under its scalar free factor. The part with
\(B_n<\tau/2-D\) costs an extra \(C_M(1+s(D+\tau))^{-M}\) for \(D\ge0\). Indeed the
inserted factor starts at zero in this coordinate up to radial tails, the subsequent
coefficients have radial displacement cost \(1/s\), and the intervening propagators have
speed at most \(1/10\) up to the tails in item~\ref{fact:speed}. Divide the remaining
margin among at most \(2m+1\) factors and apply item~\ref{fact:tails}. The same estimate
holds for a variable retained from time zero with \(\tau=t_0\) and packet-dependent
constants as above.

First suppose all \(m\) labels were inserted during the evolution. If the
oldest has age at most \(4 C L_s\), the local norm is bounded by
\(C_m(sL_s)^m=C_m s^{-m\epsilon}\). Each label costs \(s\) and there are
at most \(m\) time integrals, also when one insertion creates several
labels. For an older label the strip lies behind its free trajectory.
Use the tail just proved with \(D=0\) for this label and integrate the other ordered
times. Their volume is at most \(C_m(1+\tau)^{m-1}\), so this part costs
\[
  C_{m,M} s^m\int_{4 C L_s}^{\infty}(1+\tau)^{m-1}(1+s\tau)^{-M}\,d\tau.
\]
With \(z=s\tau\) this is \(O((1+4CsL_s)^{m-M})\) for \(M>m\).
To gain \(s^P\) take \(\epsilon(M-m)>P\).

Now let \(l>0\) labels persist from time zero. For \(t_0\le 4 C L_s\)
and \(s\) below the original packet support, these labels came from
the initial energy filter. Their norm costs \(C_{\xi,m}s^l\), and later
insertions cost at most \(C_m s^{-(m-l)\epsilon}\). Relative to
\(s^{-m\epsilon}\) this leaves the factor \(s^{l(1+\epsilon)}\).
For \(t_0>4 C L_s\) use the initial tail instead. The bound is
\(C_{\xi,m,M}s^{-C_m}(1+t_0)^m(1+s t_0)^{-M}\), hence at most
\(C_{\xi,m,M}s^{-C_m-m}(1+s t_0)^{m-M}\).
Choose \(\epsilon(M-m)>P+C_m+m\).

For the incoming estimate take \(m=1\) and use the margin \(D+\tau/2\)
with \(D\ge cL_s\). Reserve any required factor \((1+sD)^{-P'}\) first.
The remaining powers of \(1+s(D+\tau)\) give the same integrable bound
for insertions and absorb the initial losses at \(\tau=t_0\), since
\(sD\ge c s^{-\epsilon}\). In each estimate the spare positive power
absorbs the packet constant on all sufficiently small bands. Only finitely
many bands remain above that packet-dependent scale. Increasing \(t_0\)
once controls all their initial terms for the entire finite list.

\subsection{Hard spatial tails}

At scale \(r\), in any old band \(s\ge r\), the one-removal functions of \(\phi_j(w)\),
\(\partial_i\phi_j(w)\) and of their hard velocities have radial derivatives of order
\(l\) bounded in norm by \(C_l r^{-C}s^{-l}\), with a fixed exponent \(C\) independent
of \(l\). Apply \eqref{eq:pull-through} with just the ground term and denominator
\(H_j(w-k)+u-E_j(w)\ge (1-|w|)u\) by \eqref{eq:recoil}. Differentiating the inverse
costs at most \(C_l s^{-l}\) relative to its \(C/s\) bound, by the kinetic estimate on
velocity times inverse. One momentum derivative and one velocity on the left cost at
most fixed additional powers of \(1/r\) by \eqref{eq:derivatives} and the same resolvent
bounds.

In physical coordinates multiplication by \(e^{-ixP_{\mathrm{hard}}}\) cancels
\(-n\cdot x\) in the relative radial coordinate. It follows that the tail
\(|B_n|>c L_r\) is rapid, even summed over old bands. In the upper band
the removed amplitude has compact support and extends smoothly across
the band edges because the ultraviolet profile and partition are smooth.
This gives the same conclusion there with a fixed radial length.

\section{A sequence of comparison dynamics}
\label{sec:comparison}

Use two field copies, physical and auxiliary. Only the physical copy is coupled. Denote
the extended dynamics by \(\mathbb H=H+H_{f,\mathrm{aux}}\). The upper component counts
as an old band throughout and has an auxiliary copy as well. The compensator is chosen
supported below \(b/4\). Let \(J\) be a smooth real momentum cutoff between zero and one
supported strictly inside the ball of \eqref{eq:induction}, equal to one on a smaller
ball.

Recording an electron momentum will sample points outside
\(\operatorname{supp}J\). For the scalar coefficients at such points
we use the extensions \(a_j,m_j\) fixed at the start of
Section~\ref{sec:limit}, with speeds below \(1/20\) and uniformly bounded
velocity derivatives of first order. Wherever \(J\ne0\) the formulas below
use the original energies and velocities. Hard eigenvectors occur only
with the cutoff \(J\).

Put \(r=r_j,\ T_j=L_r,\ \ell_j=r^{4/5}\). From now on \(h_j\) denotes
a channel packet at \(T_j\). We no longer use \(h_j\) for the momentum
margin in Section~\ref{sec:hard}. We place old bands \(<j\), including
the upper part, in the auxiliary copy and bands \(\ge j\) in the physical
copy. The isometry
\[
  \begin{aligned}
    &(Z_j h)(w)=z_{\ell_j}(p-w)h,\quad z_\ell(d)=\ell^{-3/2} z(d/\ell), \\
    &z\in C_c^\infty(\{|d|<1\};\mathbb R),\quad \|z\|_2=1.
  \end{aligned}
\]
records a momentum to precision \(\ell_j\). At each recorded momentum \(w\)
evolve from \(T_j\) to \(T_{j+1}\) by the exactly solvable operator
\begin{equation}\label{eq:evolution}
  M_j(w)=E_j(w)+v_j(w)\cdot(p-w)+H_{f,\mathrm{channel}}
                            -e v_j(w)\cdot A_s(x),
\end{equation}
where \(s\) as a subscript on fields denotes \emph{all} bands \(i\ge j\). Call the
resulting vector \(h_w(t)\), initially \((Z_j h_j)(w)\). At the end apply
\begin{equation}\label{eq:removal}
  B_j(w)=W(-e^{-ikx} f_{j,v_j(w)}),\qquad
  h_{j+1}=Z_j^* B_j(w) h_w(T_{j+1}),
\end{equation}
and move band \(j\) to the auxiliary copy by relabeling. This recursion is contractive.
Norms with a free \(w\) variable include integration in \(w\).

At velocity \(a=v_j(w)\) put \(F_x=e^{-ikx} f_{s,a}\) on all remaining
soft bands. The evolution over time \(\tau\) is
\begin{equation}\label{eq:forced}
  W(F_x)\exp[-i\tau(E_j(w)-D_s(a)+a\cdot(p-w)+H_{f,\mathrm{channel}})]W(-F_x).
\end{equation}
The two Weyls in this expression are taken with a common temporary lower cutoff and
combined before its removal. The net displacement at final position \(x\) is
\(e^{-ikx}(1-e^{-i(u-k\cdot a)\tau})f_{s,a}\). Its norm on a band of size \(s'\) is
\(O(\min(1,s'|\tau|))\). The sine phase converges absolutely.

Formula \eqref{eq:forced} follows by completing the square, since conjugating
\(a\cdot p+H_f\) by \(W(F_x)\) in this order contributes
\(-\Phi((u-k\cdot a)F_x)+D_s(a)\). It also follows from the forced translation equation
on finite-sector vectors. In particular \eqref{eq:evolution} transports the position by
exactly \(a\tau\).

\subsection{Uniform estimates used by this recursion}

Start at some \(j_0\) with no old auxiliary photons, and \(h_{j_0}\) obtained by taking
the hard ground coefficient of a packet as in \eqref{eq:localization} in the hard gauge,
with multiplier \(J(p)\). The same local and global bounds hold for
regular restarts with the interior-supported tests of
Section~\ref{sec:scales}, now with constants allowed to depend on the
datum. Old auxiliary photons of a general restart need not be exterior
at entry. We prove that extra condition for the forward approximants in
Section~\ref{sec:limit}.

At a running scale \(r\), write \(s'\) for a band size and
\(L_{s'}=(s')^{-1-\epsilon}\). The three bounds we need are as follows.
\begin{itemize}
\item For \(s'\le r\) the local removal bounds of \eqref{eq:localization} with any fixed
enlarged constant hold for \(h_w(t)\), including after \eqref{eq:removal} on the band
being removed. The incoming tail at \(B_n<-c L_{s'}\) is rapid for any fixed \(c>0\)
before removal.
\item Once removed, the norm of \(1_{B_n<t/4}a_{s'} h_w(t)\) is rapid in the \emph{current}
scale, summed over removed bands. Here the clock starts at \(T_{j_0}\), so the first
removal has free travel time \(T_{j_0+1}-T_{j_0}>T_{j_0+1}/2\).
\item Global band removal moments of order \(m\) cost \(C_m(s')^{-m/2}\), for bands of size
\(s'\) not yet removed and also after removal. Fixed number moments on all removed bands
together thus cost only powers of \(1/r\).
\end{itemize}

Taking the initial hard ground coefficient is contractive. Its only nonlocal
operation in \(x\) is a momentum multiplier with \(l\)-th derivative bounded by
\(C_l r_{j_0}^{-l}\). This follows from local analytic projections on circles of radius
proportional to \(r_{j_0}\), choosing the real normalized sign continuously.
Consequently \eqref{eq:localization} passes to it by item~\ref{fact:tails} of
Section~\ref{sec:propagation}. The same applies to \(Z_i,Z_i^*\) with length
\(\ell_i^{-1}\).

For an unremoved variable the homogeneous propagation formula for a removal is free
translation of \(y\), the electron translations in \eqref{eq:forced}, and
multiplications local in \(x\), interspersed with these contractions. The inhomogeneous
contribution over one interval is a sum of the local insertion \(e^{-ikx}f_{s',a}\) and
the translated negative of the same insertion at the initial position. Equivalently
integrate the source \(ie^{-ikx}e\, a\cdot G_{s'}\) along the translations. It costs at
most \(C s'\) per unit time.

In an \(m\)-fold removal formula each retained variable follows one such history, with
an initial removal or a source. This follows by commuting the annihilators successively
through \eqref{eq:forced}. Multipliers in \(w\) have uniformly bounded coefficients for
these insertions. The total time up to removal is at most \(C L_{s'}\). Thus each
inserted variable costs at most \(C(s')^{-\epsilon}\), including the bounded terminal
Weyl. This proves the global moment estimate from item~\ref{fact:domains} of
Section~\ref{sec:propagation}, with the same argument for an initially smooth packet.

For the local estimate, every initial variable contributing to the requested local
output is in the enlarged local interval, up to rapid tails. Indeed the total drift is
at most \(C L_{s'}\), and the smoothing lengths up to that scale sum to at most
\(C((s')^{-4/5}+r_{j_0}^{-1})\). Apply item~\ref{fact:tails} with extra margin
\(cL_{s'}\), using global moments on discarded pieces. Initial local moments and the
integrated source bound give the claim.

For the incoming estimate use the positive drift at least \(19/20\) per unit time,
\eqref{eq:localization} for an initial variable, and the localization of each insertion,
with radial length \(1/s'\). The same bounds with extra margin \(D\ge c L_{s'}\) hold
with arbitrarily high inverse powers of \(s'D\), up to fixed polynomial losses in
\(1/s'\).

For the exterior estimate use \eqref{eq:forced} \emph{on the last interval of
interaction of that band}. In \eqref{eq:removal} the terminal local term cancels
exactly. The two remaining contributions are the translated initial removal and the
translated negative local insertion at the beginning of that interval. Both have drift
at least \((19/20)(T_{i+1}-T_i)\) by the time of removal at \(T_{i+1}\), for band \(i\).

Subsequently no new insertion occurs in this band. At any later \(t\) the margin over
\(t/4\) is at least \(c t\). The incoming estimate at the beginning of the last
interval, with this enlarged margin, and the displacement bounds for all later
contractions prove the rapid estimate.

More explicitly, after allowing for the band sum, each discarded tail costs
at most \(C_D r^{-B}((rt)^{-1}+r^{-4/5}/t)^D\), where the exponent \(B\)
accounts for the fixed moment losses and is independent of \(D\).
Since \(rt\ge r^{-\epsilon}\), a desired power \(r^A\) follows by taking
\(\epsilon D>A+B\). This fixes a finite displacement order, hence only
finitely many incoming powers and margins in \eqref{eq:localization}.

In particular, in any fixed product of local soft fields each \(A_s\)
costs \(C r^{1-\epsilon}\) on these vectors, and each space or free-time
derivative adds a power \(r\). A field with form factor \(f_{j,a}\) in the
band being removed costs \(C r^{-\epsilon}\).

To see this, cut a test function in \(B_n\) at \(C L_{s'}\). The omitted relative
Fourier tail is rapid. On the retained part use the local removal bound and
Cauchy-Schwarz.

For products on distinct bands, the corresponding local number operators commute at
fixed \(x\), so H\"{o}lder and higher single-band moments suffice. For equal bands normal
order and use the CCR. Sum the geometric series for positive powers. These bounds hold
for inserted field factors with uniformly smooth rescaled radial coefficients and
bounded angular coefficients. They also hold with the local interval enlarged by any
fixed multiple of \(L_{s'}\).

Put \(d=p-w\) and \(b_i=d_i-eA_{s,i}(x)\). In this calculation \(d_i\)
denotes a momentum component, distinct from the shell energy shift
\(d_i(w)\) in \eqref{eq:energy-tail}. We need
\begin{equation}\label{eq:momentum}
  \begin{aligned}
    \|d h_w(t)\|+\|b h_w(t)\|&\le C\ell_j, \\
    \|b_i b_l h_w(t)\|+\|d_i d_l h_w(t)\|&\le C\ell_j^2.
  \end{aligned}
\end{equation}
Initially a derivative \(d\) on \(Z_j h_j\) costs \(\ell_j\), with the same localized
bounds after division by \(\ell_j\), by the differentiated smooth multiplier.

Under \eqref{eq:forced} differentiating in \(x\) inserts fields with coefficient \(k f\)
and scalar terms bounded by \(C r\). The translated insertions stay in the enlarged
local intervals. Two derivatives either insert two such fields or one with an extra
power of \(k\). This proves \eqref{eq:momentum}, including the mixed estimates with one
derivative and one field, by the preceding moment bounds. The terminal Weyl obeys the
same estimates. This proof does not differentiate the initial packet itself.

\subsection{Reconstruction commutator}

Reconstruction commutes with momentum. Each soft field, however, shifts
the electron momentum in the reconstruction kernel. Let \(Z^*=Z_j^*\)
and let \(P\) be an ordered monomial of degree \(d\le3\) in \(p-w\) and the components
of \(A_s\), with a field present. On the output side a factor \(p-w\) means passing
\(p\) through reconstruction and subtracting the reconstructed factor \(w\). The other
factors may carry uniformly bounded recorded-space tensor multipliers that commute with
the soft fields. When moving the monomial through reconstruction, the error on
\(h_w(t)\) has norm at most
\begin{equation}\label{eq:reconstruction}
  C r^{2-\epsilon}\ell_j^{-1}\ell_j^{d-1}.
\end{equation}
In particular fixed hard vector multipliers of norm \(C r^{-1/2}\) can be included with
that extra loss. To verify the estimate first commute all momentum factors to the right,
including the differentiated fields this creates. Each differentiated field gains a
factor of its band size in place of a momentum factor, which suffices since
\(r\le\ell_j\).

For \(l\) field factors written in creation and annihilation form, the difference at
output momentum \(p\) contains
\[
  z_\ell(p-w+K)-z_\ell(p-w),\qquad K=\sum_{i=1}^l \pm k_i.
\]
The signs record momentum transfer. Only the size is needed. Taylor expand in \(K\)
through degree 11. The coefficient of degree \(m\) as an operator integrating the
recorded variable at fixed momentum costs \(C_m\ell^{-m}\) by Cauchy-Schwarz. Every
monomial in the photon momenta is precisely a product of differentiated local fields (or
of their creation and annihilation parts) \emph{before} this leftmost multiplier. Its
cost, summed over bands, is at most \(C_m r^m(r^{1-\epsilon})^l\), with the already
differentiated factors and the remaining momentum factors counted as above.

Normal ordering introduces contractions bounded by the corresponding products of
one-particle norms. The first Taylor term gives \eqref{eq:reconstruction}, and
subsequent terms are smaller.

The linear term needs the local field bound. In the remainder twelve
powers of the small ratio \(r/\ell\) let us use global number moments.
For fixed band sizes \(s_1,\ldots,s_l\) the remainder costs at most
\[
  C ((s_1+\cdots+s_l)/\ell)^{12}\prod_{i=1}^l s_i^{1/2}
\]
times the bounds for the remaining momentum derivatives. Indeed the integrated Taylor
coefficient at each fixed list of photon momenta has operator norm at most
\(C\ell^{-12}\) from recorded to output space, independently of the shift by a fraction
of \(K\).

For annihilations, Cauchy-Schwarz in the removed variables gives their form factor norms
and the joint removal norm. For creations, symmetrize the inserted variables by the
orthogonal symmetrizer, at cost at most the product of square roots of the final band
numbers. On each input number sector these weights are bounded by the corresponding
products of \((N_{s_i}+l)^{1/2}\). The global moment bounds and H\"{o}lder yield the
indicated estimate, also for mixed terms after normal ordering.

The normalized derivatives \((p-w)^a/\ell^{|a|}\) of the interval vector have the same
global band bounds. To see this, differentiate \eqref{eq:forced} as in
\eqref{eq:momentum} and use higher moments for the extra local fields.

Summation of the remainders gives at worst \(C(r/\ell)^{12}r^{l/2}\). For
\(1\le l\le d\le3\) this is sufficient for \eqref{eq:reconstruction}, with the remaining
factors counted as above. This proof does not require passing a momentum-dependent Weyl
operator through the recorded integral.

\section{The physical identification and the error per interval}
\label{sec:identification}

The hard photons near the electron must stay in the physical copy. The
outgoing photons in the auxiliary copy must return to it. The gap between
their radial positions lets us do both with one rotation. For each old band,
including the upper part, rotate the two copies in the radial Fourier
coordinate by angle
\[
  (\pi/2)\,\eta((y-n\cdot x)/t),
\]
where \(\eta\) is smooth, zero below \(1/12\) and one above \(1/6\). Use the sign taking
an auxiliary photon to a positive physical photon at full rotation. Let
\(\mathcal R_j(t)\) be the second quantization of these rotations and
\(\mathcal T_j=e^{-ixP_{<j}}\) for the physical hard field, including the upper part.
Define the contraction
\begin{equation}\label{eq:identification}
  I_j(t)h=\mathcal R_j(t)\mathcal T_j [J(p)\phi_j(p)h].
\end{equation}
The bracket means a momentum multiplier inserting a hard vector with the unrotated band
allocation of Section~\ref{sec:comparison}. During an interval use the corrected vector
\begin{equation}\label{eq:corrector}
  \Xi_j(t)=\mathcal R_j(t)\mathcal T_j Z_j^*
  J(w)\left[\phi_j(w) h_w(t)+
        \sum_i \partial_i\phi_j(w)\,b_i h_w(t)\right].
\end{equation}
Tensor products in the bracket are understood. The correction costs \(C r^{-1/2}\ell_j\)
by \eqref{eq:derivatives}, \eqref{eq:momentum}. The uncorrected expression differs from
\(I_j(t)Z_j^*h_w(t)\) by the same bound. In fact for \(m=J\phi_j\), at fixed electron
momentum the integrand contains \(m(w)-m(p)\), bounded by \(C r^{-1/2}\ell_j\) on the
support of \(z_\ell(p-w)\). The same replacement is valid for \(m=J\phi_{j+1}\).

The cost of differentiating the rotation depends on which photons reach
its transition region. Before rotation the physical hard photons have rapid
tails above \(B_n=t/16\). The auxiliary photons have rapid tails below \(B_n=t/5\). These
follow from Sections~\ref{sec:propagation} and~\ref{sec:comparison} with the indicated
margins and item~\ref{fact:tails} applied to reconstruction. The hard phase shifts the
physical coordinate by exactly \(n\cdot x\).

The assertions continue to hold after one velocity acts, and for the correction in
\eqref{eq:corrector}. Derivatives on the hard factor were treated in
Section~\ref{sec:propagation}. A derivative on the channel factor was treated in
\eqref{eq:momentum}, by propagated differentiated initial data plus local field
insertions.

A soft field or an additional hard field can cost polynomial factors only in these tail
bounds. For instance on the support of a retained old variable one may first cut all
hard number moments at a large polynomial using higher moments. For soft fields use
Cauchy-Schwarz with higher soft field moments, since they commute with the retained old
removal and its relative position cutoff. The same argument applies to hard fields on an
auxiliary tail. For a physical hard tail commute the removal through a hard field. Its
extra contraction is localized by the smooth band form factor. This proves the
assertions for products of the indicated fixed degrees.

Write \(S\) for the one-particle rotation on the old modes of both copies,
\(\mathcal R=\Gamma(S)\) and \(L_\mu=S^*\partial_\mu S\). Differentiating
the tensor product on each finite sector gives
\[
  \begin{aligned}
    \partial_\mu\mathcal R
       &=\mathcal R\,d\Gamma(L_\mu),\\
    \partial_\nu\partial_\mu\mathcal R
       &=\mathcal R\big[d\Gamma(L_\nu)d\Gamma(L_\mu)
                         +d\Gamma(\partial_\nu L_\mu)\big].
  \end{aligned}
\]
For two spatial derivatives the product contributes
\(L_\nu\otimes L_\mu+L_\mu\otimes L_\nu\) on each pair of distinct photons.
For instance, rotate two photons initially in the first copy through
the same angle \(\theta\). The amplitude for both to be in the second
copy is \(\sin^2\theta\). Its second derivative at zero is \(2\), all
of it from differentiating different labels.

Let \(N_o\) count all old photons in the two copies, including the upper
band. Let \(Q\) project onto at least one such photon in the strip
\(t/12\le B_n\le t/6\). The derivatives vanish on \(1-Q\). On the
\(m\)-photon sector the first derivative costs \(Cm/t\), also in time
since \(B_n/t\) is bounded on the strip. The second spatial derivative
costs \(C(m+m^2)/t^2\). Since \(Q\) commutes with \(N_o\),
\[
  \begin{aligned}
    \|Q\psi\|^2&\le\langle\psi,d\Gamma(1_{\mathrm{strip}})\psi\rangle,\\
    \|(1+N_o)^2Q\psi\|&\le
       \|(1+N_o)^4\psi\|^{1/2}\|Q\psi\|^{1/2}.
  \end{aligned}
\]
The strip lies strictly between \(t/16\) and \(t/5\). The preceding
one-removal bounds therefore give \(\|Q\psi\|=O(r^A)\) for every required
\(A\), also for the correction and after one velocity acts. The fourth
weight costs at most \(C r^{-b_0}\) by item~\ref{fact:domains} and the
global band moments of Section~\ref{sec:comparison}. To gain \(r^P\)
after a further loss \(r^{-B}\), including any time integration, choose
\(A>b_0+2(P+B)\) before fixing the displacement order. Indeed the
second inequality gives \(O(r^{(A-b_0)/2})\) before that loss. Truncating in \(N_o\) and passing to
the limit with these moments extends the product rule to the inputs of
\eqref{eq:corrector}.

The coupling test in band \(s'\) is localized at \(B_n=0\) on the scale
\(1/s'\). The rotation changes it only in a rapid tail, also after one
spatial derivative. The difference can reach \(u=0\), so we use its
ordinary one-particle norm together with the old number moments. This
avoids an inverse-frequency weight on the rotated test.

For the energy commutator the input has frequency \(v\ge s'/2\).
Across to \(u<0\) the diagonal part of the rotation kernel vanishes.
Fourier transformation of its derivative and division by the frequency
difference bound the remaining kernel by
\(C_M |u-v|^{-1}(1+t|u-v|)^{-M}\), uniformly in \(x\).
Since \(|u|\le |u-v|\) and the half-lines are separated by \(s'/2\),
Schur integration gives arbitrary inverse powers of \(s't\), also with
one extra factor \(|u|\). Increasing \(M\) absorbs the number moments
and the band sum. We may thus use \(u\) in place of \(|u|\) on both
sides of this commutator up to rapid error.

With linear dispersion the commutator reduces to differentiation of the
rotation in the radial position, up to a factor of modulus one. It obeys
the first derivative bound on the same strip. Thus the error made by
passing \(i\partial_t-\mathbb H\)
through \(\mathcal R_j\) in \eqref{eq:corrector} is rapid. They justify the use of the
full radial line without introducing negative physical energy.

In the hard gauge the Hamiltonian before rotation is exactly
\[
  H_j(w)+H_{f,\mathrm{channel}}+V_j(w)\cdot b+\tfrac12 b^2 .
\]
When it passes through \(Z_j^*\) only the soft fields require a commutator. The terms
without a correction cost \(C r^{2-\epsilon}/\ell_j\) by Section~\ref{sec:comparison},
and those with a correction have the additional factor at worst \(C r^{-1/2}\ell_j\),
using \(\|V_j\partial_i\phi_j\|\le C r^{-1/2}\) and \eqref{eq:momentum}.

In this use of \eqref{eq:reconstruction} the rightmost \(b_i\) in the correction stays
on the recorded side. The same Taylor proof applies, leaving that factor on the input.
The needed bound for a local field on this input follows from \eqref{eq:momentum} and
its mixed versions. Terms from \(b^2\) have an extra differentiated field or momentum
factor.

The role of the derivative in \eqref{eq:corrector} is now visible.
The identity \((H_j-E_j)\partial_i\phi_j=-(V_{j,i}-v_{j,i})\phi_j\)
cancels the term linear in \(b\) from the velocity fluctuation.
Suppressing the factors \(J(w),\mathcal T_j,\mathcal R_j,Z_j^*\), we are
left after the commutations with
\[
  \begin{aligned}
    &-\tfrac12\phi_j b^2 h_w+ \sum_i (\partial_i\phi_j)[b_i,M_j]h_w \\
    &\quad {}-\sum_{l,i}(V_{j,l}-v_{j,l})(\partial_i\phi_j)b_l b_i h_w -\tfrac12\sum_i(\partial_i\phi_j)b^2 b_i h_w .
  \end{aligned}
\]
The terms thus have two or three \(b\)'s, or the commutator of \(b_i\) with \(M_j\). The
latter costs \(C r^{2-\epsilon}\) by the space and free-time derivative estimates, since
equal-time vector potential components commute. The third-order analogue of
\eqref{eq:momentum} follows by the same three differentiations of \eqref{eq:forced}, or
by the field bounds with up to six removals. Thus
\begin{equation}\label{eq:residual}
  \|(i\partial_t-\mathbb H)\Xi_j(t)\|
  \le C\{r^{2-\epsilon}/\ell_j+
           r^{-1/2}(\ell_j^2+r^{2-\epsilon})\}+O_N(r^N).
\end{equation}
For the data in \eqref{eq:localization}, all field-energy moments at every finite stage
are finite. This follows from item~\ref{fact:domains} of Section~\ref{sec:propagation}
for the starting state, and then from the uniform bounds at fixed times on weighted
one-particle norms of the combined displacements in \eqref{eq:forced}, the CCR and the
energy-preserving momentum multipliers. The same assertion applies to smooth restarts
below.

The old bands have finite number moments, and their radial Fourier rotations preserve
the free energy domain by the derivative and leakage estimates just given. Only bounded
recorded momenta enter \eqref{eq:corrector}.

Thus the identities can also be derived weakly on the core of
Section~\ref{sec:propagation}, first with a positive lower cutoff in \eqref{eq:forced}
removed after combining the Weyls. Integrability of the right side gives the norm
Duhamel inequality by extending the weak identity to the operator domain in graph norm
and testing against backward solutions with compact spectral support. All field products
here have the indicated finite moments. No bound on the sum of the soft band numbers is
used.

\paragraph{Joining two intervals.}
Only the new band's rotation remains after cancelling the common old rotations and hard
phase. In \eqref{eq:identification} at the next scale replace \(J(p)\phi_{j+1}(p)Z_j^*\)
by \(Z_j^*J(w)\phi_{j+1}(w)\) as above and then use \eqref{eq:induction}. Write
\(g_w=B_j(w)h_w(T_{j+1})\). On the new band we must compare
\begin{equation}\label{eq:join}
  \begin{aligned}
    &R(x)e^{-ixP_j}Z_j^*\{W(f_{j,v_j(w)})\Omega\otimes g_w\} \\
    &\qquad\text{with}\quad Z_j^*\{h_w(T_{j+1})\otimes\Omega\},
  \end{aligned}
\end{equation}
where \(P_j\) in this display acts only on the physical new band. The common factors
\(J(w)\phi_j(w)\) can be retained in both integrands.

The hard phase in \eqref{eq:join} acts on the coherent factor, while the
rotation depends on the output position. To compare at one position use
the kernel of \(Z_j^*\), up to the unitary Fourier normalization,
\[
  Z_j^*G(x)=\int \ell^{3/2}\check z(\ell d)
                        (\mathcal F_w^{-1}G)(d,x-d)\,dd .
\]
Cauchy-Schwarz in \(d\) and Plancherel in \(w\) give the contraction bound. Moving
\(e^{-ixP_j}\) inside costs at most \(C\ell^{-1}\|P_j G\|=O(r/\ell)\), using
\(|d|\check z(\ell d)\) in the first factor. This uses the band momentum of the
\emph{coherent vacuum factor} only.

Next move \(R(x)\) inside. Displacements above \(t/100\) cost rapid tails by Schwartz
decay. At smaller displacements the two rotations agree except on a slightly enlarged
transition interval in \(B_n\) at the input position. The difference of the two second
quantizations is bounded by twice the norm of the projection onto at least one photon
there. This projection can be taken independent of \(d,w\) at the input position. Apply
the same kernel estimate and the exterior and hard bounds, here simply Fourier
localization of the coherent function. Hence this exchange costs a rapid error.

Inside the integral the rotation leaves the local displacement unchanged up to rapid
error and swaps the exterior photons of \(g_w\) into the physical copy up to rapid
error. This follows from Weyl covariance and the bound on the probability of any photon
outside the region of exact swap. The resulting displacement cancels \(B_j(w)\) exactly.
This proves \eqref{eq:join} with error \(O(r/\ell)\) plus rapid tails. It is important
that the band is relabeled \emph{after} its local displacement has been removed.

Combining \eqref{eq:identification}--\eqref{eq:join},
\(T_{j+1}-T_j\le C r^{-1-\epsilon}\), and the endpoint errors gives
\begin{equation}\label{eq:telescoping}
  \begin{aligned}
    &\|e^{iT_{j+1}\mathbb H} I_{j+1}(T_{j+1})h_{j+1} -e^{iT_j\mathbb H}I_j(T_j)h_j\| \\
    &\qquad\le C r^{\gamma},\qquad \gamma=1/16.
  \end{aligned}
\end{equation}
Indeed, integration of \eqref{eq:residual} gives exponents
\(2-\epsilon-4/5-(1+\epsilon)=0.18\) for reconstruction,
\(2(4/5)-1/2-(1+\epsilon)=0.09\) for the quadratic term and
\(2-\epsilon-1/2-(1+\epsilon)=0.48\) for the field derivative.
All exceed \(1/16\), as do the endpoint exponents \(1/8,3/10,1/5\).

For the prepared unit packets the constant in \eqref{eq:telescoping}
depends only on the fixed model, cutoffs, margins and finite orders
chosen for \eqref{eq:localization}. It is independent of the packet,
its waiting time and the sufficiently late starting scale. For direct
restarts the corresponding bounds may depend on the regular datum.

\section{Identification with a time-independent channel}
\label{sec:limit}

Summability in \eqref{eq:telescoping} alone would leave the dynamics of
the limiting radiation undetermined. We now identify the datum of a
recursion in the fixed channel of \eqref{eq:generators}. In this section
\(N\) counts photons in the whole channel Fock space. We use this number
only on regular data and pass to arbitrary data by contractivity.

For the all-momentum convention in Section~\ref{sec:comparison} take a smooth cutoff
\(\chi\) equal to one on a neighborhood of \(\operatorname{supp}J\), supported in the
ball of \eqref{eq:induction}. Use the extensions
\[
  \begin{aligned}
    &E^g=E_*+\chi(E-E_*),\quad a_j=\nabla [E_*+\chi(E_j-E_*)], \\
    &m_j=E_*+\chi(E_j-D_s(v_j)-E_*).
  \end{aligned}
\]
Use \(a_j\) for the velocity in \eqref{eq:evolution}--\eqref{eq:forced} and
\(m_j+D_s(a_j)\) for the constant term in \eqref{eq:evolution}. They agree with the
given coefficients wherever \(J\ne0\). Throughout this section write \(E,v\) for the
extensions \(E^g,\nabla E^g\). We have
\[
  \|m_j-E\|_\infty\le Cr^{1+1/8},\qquad
  \|a_j-v\|_\infty\le Cr^{1/2+1/16},\quad \|\partial a_j\|_\infty\le C.
\]
The smooth symbols satisfy \(\|\partial^l a_j\|\le C_l r^{1-l}\) for \(l\ge1\), and
\(\|\partial^l m_j\|\le C_l r^{2-l}\) for \(l\ge2\) on the support region.

For these loose estimates one can use the analytic contour on a radius
\(c\sqrt r/(j+1)^2\) as in Section~\ref{sec:hard}, subtracting the affine part and using
the real Hessian estimate for the second derivative. For \(l\ge3\) the bound
\(C_l r( (j+1)^2/\sqrt r)^l\) suffices. One also has \(\|\nabla m_j-a_j\|\le C r\). The
cutoff is chosen with the extended speeds below \(1/20\), using \eqref{eq:dispersion},
\eqref{eq:velocity} and reducing \(b\).

Put \(F=E(p)+H_{f,\mathrm{channel}}\) and
\begin{equation}\label{eq:dressing}
  \begin{aligned}
    &C_j(t,p)=W(e^{-ik\cdot v(p)t}f_{s,v(p)})W(-e^{-iut}d_p), \\
    &\mathcal D_j(t)=C_j(t,p)e^{-itF}.
  \end{aligned}
\end{equation}
All sufficiently late soft bands are in the region \(\zeta=1\). The common-cutoff
convention of \eqref{eq:forced} applies. This is a unitary multiplier in electron
momentum. The functions \(d_p\) are the physical functions of Section~\ref{sec:model}
lifted by the partition, for the extended velocity. The corresponding multiplier with
velocity \(a\) held fixed is written \(C_j(t;a)\).

The inverse and forward uses of the dressing have different requirements.
In the inverse direction convergence for each datum suffices. In the
forward direction the norm of the limiting map must also be known.
We establish these two assertions together.
\begin{equation}\label{eq:convergence}
  \begin{aligned}
    \text{(i)}\quad &\mathcal D_j(T_j)^* h_j\text{ converges strongly for any starting datum of~\eqref{eq:removal}}, \\
    \text{(ii)}\quad &W_J h=\lim_{j\to\infty} e^{iT_j\mathbb H} I_j(T_j)\mathcal D_j(T_j) h \\
    &\text{exists and }\|W_J h\|=\|J(p)h\| .
  \end{aligned}
\end{equation}

\subsection{Estimates for the channel comparison}

For \(T_j\le t\le T_{j+1}\), the combined displacement in \eqref{eq:dressing} has norm
at most \(C(1+|\log r|)^{1/2}\). The derivative in a velocity parameter, including the
scalar phase derivative, costs \(C(1+|\log r|+rt)\) as a map from \(D((N+1)^{1/2})\) to
norm. Indeed the soft integrals have weight \(du/u\) times the vanishing difference of
exponentials or its sine, and a velocity derivative on an exponential brings \(tu\). The
other bands give a logarithm.

These estimates follow directly by differentiating Weyl operators on finite vectors and
using \(\|\Phi(g)\xi\|\le 2\|g\|\|(N+1)^{1/2}\xi\|\). Consequently replacing \(v(p)\) by
\(a_j(w)\) across \(Z_j\) or \(Z_j^*\) costs
\begin{equation}\label{eq:velocity-error}
  C r^{-2\epsilon}(\ell_j+r^{1/2+1/16})\|(N+1)^{1/2}\xi\|.
\end{equation}
For reconstruction the norm on the right includes the recorded variable. Apply
Cauchy-Schwarz in that variable at fixed \(p\). An adjoint Weyl satisfies the same
estimate. Replacing \(E(p)\) by \(m_j(w)+a_j(w)\cdot(p-w)\) across the multiplier over a
time \(O(T_j)\) costs
\begin{equation}\label{eq:phase-error}
  C T_j(r^{1+1/8}+r^{1/2+1/16}\ell_j+\ell_j^2).
\end{equation}

The version of \(C_j(t;a)\) with the first plane wave evaluated at \(x\) instead of
\(at\) will be denoted \(C_j^x(t;a)\). It is a multiplier in position for fixed \(a\).
On \(|x-at|\le r^{-9/10}\) its difference from \(C_j(t;a)\) is bounded on a vector by
\(C r^{1/10}\|(N+1)^{1/2}\xi\|\), with an additional scalar error of the same order. In
fact the displacement difference has norm \(C r|x-at|\), and all scalar cross phases
involving that difference are bounded by \(C r|x-at|\) by absolute radial integration.

Outside use twice the vector tail. The same holds for adjoints. In particular the
substitution costs \(O(r^{1/16})\) whenever
\begin{equation}\label{eq:localization-channel}
  \|(N+1)^{1/2}\xi\|\le C r^{-2\epsilon},\qquad
  \|(x-at)\xi\|\le C r^{-4/5}.
\end{equation}
The squared position norm here and below sums over the three coordinates.

For any recursion from regular initial data the bounds \eqref{eq:localization-channel}
hold on each recorded interval, including just after the terminal Weyl,
with constants allowed to depend on the datum. The number estimate uses
only the removal formula and the triangle inequality. The square root
number norm increases by at most the norm of a Weyl displacement on each
step, by the removal formula and the triangle inequality. The displacement in
\eqref{eq:forced} has norm at most \(C(1+|\log r|)^{1/2}\) and the terminal one costs a
constant. Thus this norm grows at most polynomially in \(1+|\log r|\).

Recording or reconstructing commutes with number and costs \(C\ell_j^{-1}\) in position
commutator. At entry, replacing \(v(p)\) by \(a_j(w)\) in \(x-T_jv(p)\) costs
\(C T_j(\ell_j+r^{1/2+1/16})\). The operator \(x-at\) is transported exactly by
\eqref{eq:forced} and commutes with the Weyl operator in \eqref{eq:removal}. The reverse
replacement at reconstruction costs the same because the output multiplier is supported
in \(|p-w|\le\ell_j\).

Consequently at successive endpoints \(\|(x-T_jv(p))h_j\|\) increases by at most
\(C(\ell_j^{-1}+T_j(\ell_j+r^{1/2+1/16}))\). Summation of the geometric bounds proves
\eqref{eq:localization-channel}. This argument uses the contraction norm one at each
step, with additive errors.

For fixed \(w\), \eqref{eq:forced} has the exact identity
\begin{equation}\label{eq:comparison-identity}
  U_j(w;t,t_0)=C_j^x(t;a)\,
  e^{-i(t-t_0)(m_j(w)+a\cdot(p-w)+H_f)}
  C_j^x(t_0;a)^*,\qquad a=a_j(w),
\end{equation}
since the outgoing displacement evolves freely. At the end,
\(B_j(w) C_j^x(t;a)=C_{j+1}^x(t;a)\). These statements hold by the common-cutoff Weyl
identities. No divergent separate phase is dropped.

Write \(t_0=T_j, t=T_{j+1}\) for this computation and \(F_w=m_j(w)+a\cdot(p-w)+H_f\). In
the comparison of \(\mathcal D_{j+1}^* h_{j+1}\) to \(\mathcal D_j^* h_j\), move the
outgoing adjoint across \(Z_j^*\) by \eqref{eq:velocity-error}, make the position
substitution by \eqref{eq:localization-channel}, and use \eqref{eq:comparison-identity}.
In norm up to \(O(r^{1/16})\) this gives
\[
  \begin{aligned}
    &e^{itF} C_{j+1}(t,p)^* Z_j^* B_j h_w(t) \\
    &\qquad \simeq e^{itF} Z_j^* C_{j+1}^x(t;a)^* B_j h_w(t) \\
    &\qquad =e^{itF} Z_j^* e^{-i(t-t_0)F_w} C_j^x(t_0;a)^* Z_j h_j \\
    &\qquad \simeq e^{it_0 F} Z_j^* Z_j C_j(t_0,p)^* h_j .
  \end{aligned}
\]
At entry undo the substitution, then \eqref{eq:velocity-error} across \(Z_j\).

The phase through reconstruction costs \eqref{eq:phase-error} and the remaining
\(Z_j^*Z_j\) is the identity. Thus the difference is \(O(r^{1/16})\).

The same argument without \eqref{eq:removal} works at intermediate times with
\(Z_j^* h_w(t)\) and \(\mathcal D_j(t)\). This proves (i) for regular data and hence for
all data by contraction and density.

\subsection{Forward approximants}

For (ii) take smooth compactly supported electron momentum data and
regular photon tests supported inside the bands as in
Section~\ref{sec:scales}. Restart the comparison at each \(T_j\) with
\(h_j=\mathcal D_j(T_j)h\). The number estimate and \eqref{eq:localization-channel} at
that time are uniform by differentiation of \eqref{eq:dressing} on these data.

To apply \eqref{eq:residual}--\eqref{eq:telescoping}, use the smooth version of this
initial vector obtained by substituting \(a_j(p),m_j(p)\) in \eqref{eq:dressing} and its
free phase. The norm change is \(O_h(r^{1/16})\) by the bounds preceding
\eqref{eq:velocity-error} and \eqref{eq:phase-error}. This changes both endpoints of the
contractive comparison by the same order. The smooth version satisfies
\eqref{eq:localization-channel} since \(T_j\|\nabla m_j-v\|\le C r^{-4/5}\).

On remaining soft bands the single-band displacement norms are bounded by
\(C\min(1,s'T_j)\). Thus the local moment bounds (even the corresponding global soft
band bounds) hold. To see why the old photons are already exterior,
compare their radial positions with that of the new band.

Before electron Fourier transformation the old-band removal consists of
freely propagated data smooth after zero extension and an outgoing term
with radial factor \(e^{-iuT_j}\). Its radial Fourier tail below
\(3T_j/4\) is rapid by differentiation, since
\(s'T_j\ge r T_j\). The new-band removal has in addition a term at radial position
\(n\cdot a_j(p) T_j\), within \(T_j/20\) of zero up to rapid tails beyond \(T_j/12\).
These estimates use Plancherel in electron momentum.

The electron tail outside \(|x|>T_j/9\) is likewise rapid. For a direct estimate in the
electron Fourier integral use the phase \(p\cdot x-T_j m_j(p)\). Its gradient there has
norm at least \(c(|x|+T_j)\).

For each fixed order \(l\), derivatives of the remaining vector amplitude are bounded by
\(C_{l,h} r^{-l}\) times a fixed polynomial loss in \(1/r\) independent of \(l\). Each
differentiation of a velocity-dependent plane wave on the soft bands costs \(O(rT_j)\),
derivatives of the velocity have the bounds above, and differentiated Weyls on finite
vectors cost products of these norms and logarithms. Powers of \(rT_j\) times logarithms
are bounded by the corresponding powers of \(1/r\). The same bounds hold with one
removal.

Repeated integration by parts along the phase gradient therefore gives arbitrary powers
of \((r(|x|+T_j))^{-1}\), absorbing the volume loss and band summation.

These two tail estimates give the required exterior margin for old bands. On the new
band the initial negative relative tail below \(-T_j/5\) is rapid. After the exact
last-interval cancellation the lower drift bound is
\((19/20)(T_{j+1}-T_j)-T_j/5>T_{j+1}/4\).
This proves precisely the single-interval bounds needed at restart. The finite initially
occupied bands are old for large \(j\).

Apply \eqref{eq:telescoping} at each restart and the channel comparison
\eqref{eq:velocity-error}--\eqref{eq:comparison-identity}. This proves the Cauchy
assertion of (ii) by a geometric sum.

The intermediate-time statements show that the same limit holds with \(T_j\) replaced by
any \(t\in[T_j,T_{j+1}]\) and with \(I_j(t)\mathcal D_j(t)\). Indeed
\eqref{eq:corrector} differs from the uncorrected reconstructed vector by
\(O(r^{-1/2}\ell_j)\), and \eqref{eq:residual} integrates over any subinterval. All
approximants have norm \(\|J h\|\) since the multipliers preserve electron momentum and
all copies are allocated isometrically. This proves (ii) by density.

The limit has auxiliary vacuum and has no photons in the radial extensions outside the
original band supports. Indeed the one-removal map after rotation is the tensor product
of the one-particle rotation on the removed variable and the Fock rotation on the
remainder, pointwise in \(x\). Before rotation the removed physical hard variable lies
in the identity region up to a rapid tail and the auxiliary variable in the swap region
up to a rapid tail. Thus the auxiliary row has negligible norm, and the physical row on
the removed variable differs by a rapid error from the sum of the two original removal
functions, with the same unitary on the remainder. This sum is supported in the original
positive band.

The argument works directly for \eqref{eq:identification} with the smooth restart. The
momentum-dependent hard factor has the relative hard bound by Plancherel after the
gauge, and its derivatives in momentum cost \(C_l r^{-l}\) in the integration by parts
for the auxiliary tail.

The probability of a forbidden photon is bounded by its expected number. These vacuum
projections reduce the unrotated extended evolution. The result passes from smooth
restarts to the original data by norm approximation.

\section{Range argument and removal of the extra copies}
\label{sec:range}

Let \(B=\{q:J(q)>0\}\), choosing a radial cutoff with this set a ball. By
\eqref{eq:convergence} there is an isometry \(W_+\) on the comparison space over \(B\)
with \(W_J=W_+ J(p)\). This follows first on the dense range of multiplication by \(J\)
and then by continuity. Write \(\mathcal M\) for its closed range. We first use the
model with the partition copies.

\subsection{Intertwining and field interpretation}

For a fixed real time offset \(\tau\), use times \(t,t+\tau\) in the interior of the
same interval in \eqref{eq:convergence}. Changing the rotation time by this offset makes
a vanishing error on the forward approximants by the hard and exterior bounds. In the
channel,
\[
  \mathcal D_j(t+\tau)^*\mathcal D_j(t)
   \ \longrightarrow\ e^{i\tau H_{\mathrm{ch}}}
\]
strongly, where \(H_{\mathrm{ch}}\) is \eqref{eq:generators}. Indeed the change in the
local displacement is \(O(|\tau|r)\) in norm, with scalar cross phase of the same order
by radial integration. The remaining product is the freely transported conjugation by
\(W(-d_q)\) in the common-cutoff convention. Norm convergence on finite vectors and
unitarity suffice. This proves \(e^{i\tau\mathbb H}W_+=W_+e^{i\tau H_{\mathrm{ch}}}\).

Space translations follow in exactly the same product by replacing \(\tau u\) by the
momentum phase. The hard gauge converts electron translation plus hard momentum to
electron translation, and the rotations use the translation-invariant relative
coordinate. Thus the total momentum generator is also \eqref{eq:generators}.

First take a transverse test \(g\) smooth with compact support inside
finitely many positive bands, as in Section~\ref{sec:scales}. Then
\begin{equation}\label{eq:photons}
  \lim_{t\to\infty} e^{it\mathbb H} W_{\mathrm{phys}}(e^{-iut}g)e^{-it\mathbb H}W_+ h
    =W_+\left[W(-d_p)^* W(g) W(-d_p)\right]h .
\end{equation}
Only the restriction of \(d_p\) to the test support is needed on the right. To check
this, insert the arbitrary-time approximant of \eqref{eq:convergence}. Conjugation by
the rotation takes the test into the auxiliary copy with vanishing error. The test is at
radial position \(t\) up to Schwartz tails and the packet is in \(|x|<t/9\) up to a
vanishing error, by the smooth approximation in Section~\ref{sec:limit}.

On this region the one-particle error is rapid and number moments cost only powers of
\(1/r\). The test now commutes with the hard gauge, the hard ground insertion and
\(J(p)\). On its bands the only Weyl in \eqref{eq:dressing} is the outgoing one. The
Weyl relations give \eqref{eq:photons}.

The unitary bound extends this identity to arbitrary packets. On a fixed
compact annulus \(\mathcal A\) with lower radius \(a>0\), regular tests
are dense, including across the band endpoints. On physical states of
bounded energy, \(N_{\mathcal A}\le H_f/a\) gives a uniform bound on the
mean annular number at every time. The field bound and Weyl relations
therefore control the change from \(g\) to a nearby test in one-particle
norm uniformly in \(t\). On the channel side use strong Weyl continuity
and the uniform bound on \(\|1_{\mathcal A}d_p\|\). Energy truncation
and unitarity now give \eqref{eq:photons} for all annular tests. This
extension will let us test the spectator directions of the partition.

The electron label \(p\) determines its asymptotic velocity \(v(p)\).
The conserved total momentum in \eqref{eq:generators} also includes
radiation. In bounded-observable form, for \(b'\in\mathbb R^3\),
\[
  \lim_{t\to\infty}e^{it\mathbb H}e^{ib'\cdot x/t}e^{-it\mathbb H}W_+ h
        =W_+ e^{ib'\cdot v(p)}h .
\]
Indeed put \(A_t=I_j(t)\mathcal D_j(t)\). The rotation and hard gauge commute with
position. Differentiating the momentum multiplier in \eqref{eq:identification},
\eqref{eq:dressing} on smooth finite packets gives
\[
  \|(x/t)A_t h-A_t v(p)h\|\le
  C_h t^{-1}(1+r^{-1/2}+r^{-2\epsilon}).
\]
The term from the electron phase is exactly \(A_t v(p)h\). The estimate is uniform on
replacing \(h\) by \(e^{i\lambda b'\cdot v(p)}h\) for \(0\le\lambda\le1\), since the
Hessian is bounded. Integrate the derivative of
\(e^{i(1-\lambda)b'\cdot x/t} A_t e^{i\lambda b'\cdot v(p)}h\), then use the
arbitrary-time limit and density.

\subsection{Approximating every vector in the low-energy space}

The gap is of order \(r\). Dividing an absolute self-energy estimate
by this gap would lose control at fixed charge. We measure only the
excess over the hard minimum and project onto the actual hard ground
vector. In the hard gauge, with the soft photons still in laboratory
coordinates, put
\[
  K_0=H_j(p)-E_j(0)+H_s.
\]
There are constants uniform for large \(j\) such that, in this gauge,
\begin{equation}\label{eq:form-comparison}
  |\langle H-E_j(0)-K_0\rangle|\le C r^{1/8}\langle K_0+r\rangle.
\end{equation}
At fixed total momentum \(P\) the kinetic velocity is \(V_j(P-P_s)\)
and \(K_0=H_j(P-P_s)-E_j(0)+H_s\). We again group the recoil before
estimating the forms, as in \eqref{eq:recoil}.

Split at \(K_0=\delta=r^{3/4}\). On the high side use the kinetic bound and
\eqref{eq:soft-bound}, putting the velocity on that side by transversality, at cost
\(C\sqrt{r/\delta}\).

On the low side \(H_s\le\delta\) and \(D_0=H_j(P)-E_j(0)\le C K_0\) as forms on that
space by \eqref{eq:velocity} and the momentum shift. The two bounds on
\(B_s\xi,D^{1/2}B_s\xi\) of Section~\ref{sec:hard} hold with \(A_s,D_0\), since \(D_0\)
acts in the hard space. Polarize \eqref{eq:velocity} with \(D_0+\delta\) and use
\(V_j(P-P_s)=V_j(P)-P_s\). This costs \(C\sqrt\delta+C\delta\) on the low-low block.

The square term costs \(Cr\). This proves \eqref{eq:form-comparison}, without a
smallness assumption on \(P\).

At zero momentum \eqref{eq:energy-tail} gives \(|E_j(0)-E_*|\le Cr^{1+1/8}\). For a unit
vector of physical energy below \(E_*+2\Delta\) we obtain
\begin{equation}\label{eq:energy-control}
  \langle K_0\rangle\le C(\Delta+r^{1+1/8}).
\end{equation}
Let \(Q_j\) take the hard ground coefficient with multiplier \(J(p)\) after undoing
\(\mathcal T_j\), leaving the soft photons untouched. The image has all old auxiliary
modes empty. Outside the smaller ball where \(J=1\),
\eqref{eq:dispersion} separates the hard bottom from \(E_j(0)\) by a
fixed positive amount. Inside it, a hard excitation costs at least
\(gr\). Dividing the excess in \eqref{eq:energy-control} by these lower
bounds and taking the square root gives
\begin{equation}\label{eq:initial-projection}
  \|\xi-I_j(T_j) Q_j\xi\|\le C(\Delta/r+r^{1/8})^{1/2}+O_N(r^N).
\end{equation}
Before rotation this is just the spectral estimate on the complement of the hard ground
vector and the region where \(J^2\ne1\). Rotating the projected vector with auxiliary
vacuum costs rapid error by the hard tail estimate.

This last bound is uniform despite the momentum dependence of
\(\phi_j(p)\). In the hard gauge the relative coordinate of a removed
physical photon becomes \(y\) alone, so Plancherel in the electron
variable gives the fiber bound directly.

Fix \(e,\kappa,b\), the momentum ball and cutoffs, the interior energy
neighborhood and all the finite orders in \eqref{eq:localization}.
Choose \(j_0\) large and then \(\Delta>0\) small, with
\(2\Delta<b/4\) and the doubled window in the fixed neighborhood.
The precise inequalities below depend only on these fixed bounds.
Now take a unit packet \(\xi\) in the dense class of
Section~\ref{sec:propagation}, supported below \(E_*+2\Delta\).

Choose its preparation time \(t_0\) and start the recursion at
\(h_{j_0}=Q_{j_0} e^{-it_0 H}\xi\). Part~(i) of
\eqref{eq:convergence} gives a datum \(h_\infty\) such that
\[
  \|h_j-\mathcal D_j(T_j)h_\infty\|\longrightarrow0.
\]
By contractivity and \eqref{eq:convergence}(ii) the limit of the sequence
in \eqref{eq:telescoping} is \(W_J h_\infty\in\mathcal M\).
The initial physical vector compared with this limit is
\(e^{i(T_{j_0}-t_0)H}\xi\). Both signs of time preserve \(\mathcal M\)
and hence its distance from the evolving packet. Summing
\eqref{eq:telescoping} and using \eqref{eq:initial-projection} gives
\begin{equation}\label{eq:distance}
  \operatorname{dist}(\xi,\mathcal M)
    \le C_1(\Delta/r_{j_0}+r_{j_0}^{1/8})^{1/2}
          + C_2\frac{r_{j_0}^{1/16}}{1-2^{-1/16}} .
\end{equation}
Here \(C_1,C_2\) are independent of \(\xi\) and \(t_0\). We absorb the
rapid projection error in \(C_1\). Only the existence of the limit in
\eqref{eq:convergence}(i) was used, so no uniform rate enters.

Explicitly, choose \(r=r_{j_0}\) so small that
\((C_1+C_2/(1-2^{-1/16}))r^{1/16}<1/4\).
Then require \(C_1\sqrt{\Delta/r}<1/4\) in addition to the window
restrictions above. Subadditivity of the square root makes the bound
in \eqref{eq:distance} strictly less than \(1/2\). It holds on the unit
sphere below \(E_*+\Delta\) by approximation with the slightly larger
dense class, even though the preparation time can vary.

Here the physical spectral space is taken on the partition supports with vacuum in the
auxiliary copy and the radial extensions. The range is inside this reducing sector by
Section~\ref{sec:limit}. Restricted to this sector the range projection commutes with
the energy projection by time intertwining.

If any part of the spectral space were missing, a unit vector in the complementary
intersection would have distance one. This proves the inverse implication from
\eqref{eq:distance}.

\subsection{Original single transverse field}

The physical partition embedding has exactly free orthogonal spectators. In the
auxiliary copy and the radial extensions we have already obtained vacuum. The
compensator is in the partition image at every radius. For a test orthogonal to that
image \eqref{eq:photons} is an ordinary Weyl intertwining, with the left hand observable
exactly constant in time for a free spectator. Hence vacuum in these spectator
directions is equivalent on the two sides. On any annulus its characteristic function
must be the vacuum Gaussian for all such tests, which characterizes the vacuum state by
the Fock Weyl representation.

Exhaust the radii by countably many annuli. This restricts the range argument to the
original photon space. Conversely all physical channel packets in this energy window
embed with these spectators empty. The resulting range identity is
\begin{equation}\label{eq:range}
  W_+ 1_{(-\infty,E_*+\Delta)}(H_{\mathrm{ch}})\mathcal C
      =1_{(-\infty,E_*+\Delta)}(H)\mathcal H.
\end{equation}
Time reversal is complex conjugation in electron position combined with photon momentum
reversal and the sign change of the vector potential. It preserves \(H\), reverses
momentum and exchanges the time directions. There is no high-energy or
external-potential assertion.

\section{Relation to earlier work and scope of the checks}
\label{sec:context}

\paragraph{The moving electron.}
Fr\"{o}hlich, Griesemer and Schlein~\cite[Hypothesis~1 and Section~9,
Theorem~30]{FGS01} proved Compton completeness at small coupling for a
particle linearly coupled to scalar radiation with a fixed positive
infrared cutoff in the interaction. Their Theorem~13 concerns existence
of asymptotic fields. For nonrelativistic QED, Chen, Fr\"{o}hlich and
Pizzo~\cite[Main Assumption~III.1 and Theorems~III.2 and~III.4]{CFP}
constructed infraparticle packets and asymptotic Weyl operators under
coupling and momentum restrictions. The inverse problem asks whether
such states exhaust a spectral subspace.

Wen~\cite[Theorem~1]{Wen} proved low-energy completeness for a spinless
electron with no infrared cutoff, a sharp ultraviolet edge at \(1\) and
\(0<\alpha<\alpha_0\). The channel there uses energy projections of the
closed span generated by prescribed simultaneous CFP limits, radiation
and translates. Our channel is specified by \eqref{eq:generators},
\eqref{eq:dressing}--\eqref{eq:convergence} and \eqref{eq:photons}.
Photon parity interchanges the two signs of the charge. The difference
in ultraviolet regularity is substantive. Wen leaves the sharp upper
copy out of the radial separation. We use rapid Fourier tails on that
copy both for the hard vector and when rotating the coupling. A jump
at the edge generally leaves a boundary term of order \(1/y\).
Passage to a sharp edge and equivalence with the prescribed simultaneous
CFP channel remain open here.

Much of the time-dependent argument is shared with Wen's
Supplement~\cite{Wen}. Sections~2--3 there, especially (1)--(4), use
a packet-dependent wait, a partition in squares, radial separation and
the clock \(r^{-1.01}\). Sections~5--8, in particular (24)--(29), use
local photon counts, rotations, a hard-vector derivative, a contracting
identification and joins between scales. The channel identification
and the uniform distance argument correspond to Sections~9--10,
(30)--(36) of the Supplement.

At fixed finite charge the spectral input and the initial approximation
change together. In place of the weak-coupling input of Section~4,
(10)--(14) of the Supplement, compactness on the whole hard spectral
slice gives the starting gap. The centered estimate
\eqref{eq:centered-velocity} and the full recoil in \eqref{eq:recoil}
propagate it. This allows \eqref{eq:form-comparison}--\eqref{eq:initial-projection}
to use the true hard ground vector and the energy above \(E_j(0)\).
No smallness of the absolute self-energy divided by the starting frequency
is needed.

\paragraph{Massive fields and bound systems.}
Derezi\'{n}ski and G\'{e}rard~\cite{DG} proved completeness for massive
Pauli--Fierz Hamiltonians. For atoms and molecules with fixed nuclei,
Fr\"{o}hlich, Griesemer and Sigal~\cite[Theorems~1--3]{FGS06} proved a
Mourre estimate, limiting absorption and local decay near the ground
energy at small coupling. Faupin and Sigal~\cite[Theorem~1.3]{FS12}
proved Rayleigh completeness below ionization at small coupling under a
spectral hypothesis and a time-uniform number or low-frequency bound.

For fixed Coulomb nuclei, Fuda and Sasaki~\cite[Section~A.1.5]{FS26}
state completeness for all bound levels below the ionization threshold
\(\Sigma\) in Theorem~A, at any fixed coupling satisfying their cutoff,
regularity and binding hypotheses, in particular \(E<\Sigma\).
Theorem~B further assumes nonzero coupling and active radii accumulating
at zero. It excludes excited eigenvalues below \(\Sigma\). In these
Rayleigh channels the material system is bound. In \eqref{eq:range}
the electron moves with the velocity that determines the displacement.

The proof in Sections~\ref{sec:model}--\ref{sec:range} is self-contained.
We use neither preprint as a premise. For papers listed with an arXiv
link, theorem numbers refer to the linked text.

The companion \texttt{verify.py} checks source integrity, scalar powers
and margins, pointwise phase scaling, two-mode normal ordering with
recoil, the two-photon rotation rule and an angular example. Its scalar
Weyl tests use floating-point arithmetic. The domains, compactness,
propagation estimates, strong limits and surjectivity in
\eqref{eq:range} require the analytic arguments above.

\section*{Author contributions and disclosure}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}